\documentclass[a4paper,11pt]{article}
\usepackage[inner=25mm,outer=25mm,top=25mm,bottom=23mm,headheight=15pt,headsep=11mm,footskip=14mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{133044}
\definecolor{leaf}{HTML}{12625F}
\definecolor{dim}{HTML}{4D6069}
\usepackage[colorlinks=true,linkcolor=leaf,citecolor=leaf,urlcolor=leaf,bookmarksnumbered=true,
pdftitle={New 2-torsion in Tate\textendash Shafarevich groups over a fixed cyclic field},
pdfauthor={},pdfsubject={AI-generated mathematics. Partial human checks and partial Lean formalization. No human peer review}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\OO}{\mathcal O}
\newcommand{\W}{\mathcal W}
\newcommand{\V}{\mathcal V}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\Sel}{\mathrm{Sel}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\ph}{\phi}
\newcommand{\ps}{\widehat{\phi}}
\newcommand{\FF}{\mathbf F_2}
\newcommand{\Dual}{^{\vee}}
\newcommand{\Kum}{\partial}
\DeclareMathOperator{\supp}{supp}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\ext}[2]{\href{#1}{#2}}
\newcommand{\axo}[1]{\texttt{\small #1}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\begin{document}
\thispagestyle{first}
\noindent{\color{leaf}\rmfamily\small\bfseries ELLIPTIC CURVES \hfill ARITHMETIC OF NUMBER FIELDS}\par
\vspace{2pt}\hrule height .65pt
\vspace{12pt}
{\raggedright\color{ink}\LARGE\bfseries
New 2-torsion in Tate--Shafarevich groups\\[3pt]
over a fixed cyclic field\par}
\vspace{6pt}
\noindent{\small\color{dim}\textbf{AI-generated mathematics.}
Independent researcher Daniele Castiglione conceived and led the project.\\
The project director checked and understood selected mathematical arguments.\\
\hyperref[contributions]{Contributions and limits, p.~\pageref*{contributions}}\enspace
$\cdot$\enspace\hyperref[shortguide]{Reading guide, p.~\pageref*{shortguide}}\enspace
$\cdot$\enspace\hyperref[replication]{Local checks, p.~\pageref*{replication}}}\par
\vspace{5pt}
\noindent\textbf{Abstract.}
Let $K$ be the cyclic field of degree $31$ and conductor $311$.
We exhibit infinitely many elliptic curves $E/\Q$ with distinct $j$-invariants
for which $E(K)=E(\Q)$ has rank two, $\Sha(E/\Q)[2]=0$ and
$\dim_{\FF}\Sha(E/K)[2]=20$.
Two isogeny descents identify the four simple Galois constituents
with those of $\Cl^+(K)[2]$ and its dual.
Neither proof of the lifting step assumes finiteness of the
Tate--Shafarevich group.
Lean checks the arithmetic for each admissible pair satisfying the inertia
conditions. The Lean infinitude theorem assumes a prime-pattern hypothesis.
Infinitude in the prescribed residue class is proved on paper.

\section{The result}
Call $(m,n)$ admissible if $m,n$ are positive integers and
\[
             m,\qquad U=m+16n^2,\qquad V=m+25n^2
\]
are primes congruent to $11$ modulo $24$. The three primes are distinct,
$12\mid n$ since $24\mid n^2$, and each is coprime to $n$.
Consider Zywina's original family \cite{Z}
\begin{equation}\label{curve}
 E=E_{m,n}\colon y^2=x(x^2-5Ux+4UV).
\end{equation}
Let $K$ be the degree-$31$ subfield of $\Q(\zeta_{311})$ and let
$\sigma\in G=\Gal(K/\Q)$ be induced by $\zeta_{311}\mapsto\zeta_{311}^{17}$.
Write $A=\Cl^+(K)[2]$ for the elements of the narrow class group killed by
two and $A\Dual=\Hom(A,\FF)$ with contragredient action.

\begin{thm}\label{main}
For every admissible pair such that $m,U,V$ are inert in $K$,
\begin{align*}
 E(K)&=E(\Q)\simeq\Z^2\oplus\Z/2\Z,& \Sha(E/\Q)[2]&=0,\\
 \dim_{\FF}\Sel_2(E/K)&=23,&
 \Sha(E/K)[2]&\simeq A\Dual\oplus A .
\end{align*}
The equality of points is via the natural inclusion. The last isomorphism
is one of $\FF[G]$-modules. As a group $\Sha(E/K)[2]\simeq(\Z/2\Z)^{20}$.
There are infinitely many distinct $j$-invariants even with
$(m,n)\equiv(11,24)\pmod{37320}$. The pair $(11,24)$ itself qualifies.
\end{thm}

To specify the action, let $f_d=\sum_i d_iX^i$ for the binary digits
$d_i$ of $d=\sum_i d_i2^i$, and put $B_d=\FF[X]/(f_d)$, with $\sigma$
acting by multiplication by $X$. We obtain
\begin{equation}\label{module}
          A\simeq B_{47}\oplus B_{59},\qquad
          A\Dual\simeq B_{61}\oplus B_{55}.
\end{equation}
Each constituent is simple of dimension five and occurs once. The reciprocal
pairs are $(47,61)$ and $(59,55)$. The pair $(37,41)$ does not occur.
The basis $1,X,\ldots,X^4$ gives the companion action on each summand.
Replacing the generator by its inverse interchanges the two lists in \eqref{module}.

\subsection{The structural statement}

For an odd Galois extension $L/\Q$ let $J=\Gal(L/\Q)$ and
$A_L=\Cl^+(L)[2]$. For any $\FF[J]$-module $M$ put
$e=\sum_{g\in J}g$, $M^0=(1-e)M$. Thus $eM=M^J$ and the new-part functor
is exact. Write $\supp M$ for the set of simple constituents.

\begin{thm}\label{structure}
Suppose that $L$ is unramified at $2$, that there is a single place above
each of $m,U,V$, and that $3$ is unramified or has a single place above it.
For every such admissible pair the following assertions hold.
\begin{enumerate}
\item For the isogeny $\ph\colon E\to E'$ with kernel generated by $(0,0)$
and its dual $\ps$, there are isomorphisms
\[
  \Sel^\ph(E/L)^0\simeq A_L\Dual,\qquad
  \Sel^{\ps}(E'/L)^0\simeq A_L .
\]
In particular $\Sel_2(E/L)^0$ is isomorphic to a submodule of
$A_L\Dual\oplus A_L$.
\item If $\supp A_L\cap\supp A_L\Dual=\varnothing$, then
\[
 \Sel_2(E/L)^0\simeq A_L\Dual\oplus A_L,\qquad
 \dim_{\FF}\Sel_2(E/L)=3+2\dim_{\FF}A_L .
\]
If $J$ is abelian and the ordinary class number of $L$ is odd, then
the support hypothesis holds and $A_L\Dual\oplus A_L$ is multiplicity-free.
\item Suppose that $J$ is abelian. If at least one simple constituent
is absent from $A_L\Dual\oplus A_L$ in each nontrivial rational character
orbit, then $E(L)=E(\Q)$. Here the constituents in an orbit are the
Frobenius orbits obtained on reduction at $2$. If the missing-constituent
condition and the disjointness hypothesis in part 2 both hold, then
$\Sha(E/L)[2]\simeq A_L\Dual\oplus A_L$.
If $[L:\Q]=p$ is prime it suffices for stability that
$2\dim_{\FF} A_L<p-1$.
\end{enumerate}
\end{thm}

An odd abelian extension of $\Q$ is automatically unramified at $2$,
since the abelian inertia group there is a quotient of $\Z_2^\times$,
a pro-$2$ group. Part 1 and the stability assertion in part 3 do not require
the lifting theorem of part 2. In particular stability is logically independent
of the computation of the exact size of the new Selmer group.

\subsection{Relation to earlier work}

On $\Sha(E/\Q)[2]$, restriction followed by corestriction
is the identity in odd degree. In Theorem~\ref{main}, \emph{new} refers
to the kernel of corestriction. Since $\Sha(E/\Q)[2]=0$, every nonzero
class in $\Sha(E/K)[2]$ is new. We make no assertion here that this
subgroup splits off the full $2$-primary group.

\paragraph{The family and its points.}
Zywina \cite[Theorem 1.2 and \S4]{Z} determines $E(\Q)$ and separates
the $j$-invariants. His two descents \cite[Lemmas 3.1--3.3]{Z} also imply
$\Sha(E/\Q)[2]=0$. Wright studies $p$-adic heights and reports
Lean proofs of several identities for the points and model
\cite[Theorems 1, 5 and \S7]{Wri}. Zywina's other results give prescribed
small ranks over a number field \cite[Theorem 1.1]{Z2} and rank one on
both sides of a fixed quadratic extension \cite[Theorem 1.2]{Z3}.
Mazur and Rubin \cite[Theorem 1.2]{MR} start with a simple abelian
variety under an endomorphism hypothesis and vary the extension.

\paragraph{Variation of the field and the curve.}
Matsuno \cite[Theorem 5.1]{M} fixes a cyclic field of odd degree $d$
and obtains curves over $\Q$ with arbitrarily many copies of
$\Z/(2d)\Z$ in the Tate--Shafarevich group upstairs. The lower bound
for $2$-torsion in \cite[Proposition 5.7]{M} comes by restriction.
Ouyang and Xie fix the variety and vary the extension in \cite{OX1}.
For a fixed cyclic extension of number fields of degree $d>1$, they vary
the elliptic curve and obtain arbitrarily many independent copies of
$\Z/d\Z$ upstairs \cite[Theorems 1.4 and 4.11]{OX2}. Their construction
forces infinitely many $j$ by making the number of multiplicative primes
unbounded. Here $d=31$. Their growth result at $2$
\cite[Theorem 5.5]{OX2} requires an extension of $2$-power degree.
Geiger \cite[Theorem B]{Gei} studies one rank-two curve
over three fixed fields and reports that restriction on the entire
Tate--Shafarevich group is an isomorphism. Ma \cite[Theorem 1]{Ma}
fixes a curve with $j=1728$. For sufficiently large primes
$p\equiv1\bmod4$, the construction varies cyclic extensions of degree
$p$ to prescribe an elementary $p$-primary group with no new points.

\paragraph{The regular representation.}
Extending Kramer \cite{Kra}, Rohrlich \cite[pp.~103--104]{Ro} gives,
for each finite Galois $L/\Q$ and $r\ge1$, a semistable curve $B/\Q$
with $r$ regular $\FF[\Gal(L/\Q)]$-modules inside $\Sha(B/L)[2]$.
This also gives infinitely many $j$ for any fixed lower bound on $r$.
Indeed, his positive integer $m$ has at least $r$ distinct prime divisors,
and $j(B)=(4096m^2+256m+1)^3/(m(16m+1))$ is nonconstant.
For $L=K$ a regular copy contains each simple once, hence all four
blocks of \eqref{module}. It also has a nonzero invariant, necessarily
from the base by restriction and corestriction. Here there are no such
invariants, and we determine the full subgroup killed by two together
with equality of points.

\paragraph{Prescribing a group.}
Kim and Yu \cite[Theorem 2 and Corollary 4]{KY} obtain large elementary
direct summands by quadratic twisting over fixed number fields.
For twists of the Fermat cubic, Wu and Zhu \cite[Theorem A]{WZ}
realize $(\Z/3\Z)^{2r}$ as the $3$-primary group at rank two for any $r\ge0$.
A twist family fixes $j$. Xu \cite[Theorems 1.1--1.2]{Xu} studies
the prime $3$ in cyclic cubic extensions over a CM base. The
prescribed-group statement in \cite{AI} varies the abelian variety
over $\Q$. See also \cite[Theorem 12.7 and Corollary 16.5]{AT}.

\paragraph{A fixed quintic example.}
OpenAI reports a closely related example for a single curve $F_1$ of
rank one with $\Sha(F_1/\Q)=0$ \cite[Corollary 22.3]{Ell}.
For $H=\Q(\zeta_{11})^+$, the companion paper
\cite[\S11.2 and Theorem 11.7]{AT} reports
$F_1(H)=F_1(\Q)$ and $\Sha(F_1/H)\simeq(\Z/2\Z)^4$,
irreducible under $\Gal(H/\Q)$. Thus unchanged points and new
$2$-torsion with a specified action already occur together in the
literature. That calculation uses leading coefficients to exhaust
the classes. Our descent uses no leading coefficient formula for
elliptic curves and no result from these preprints.

\paragraph{Descent.}
Schaefer \cite[Theorems 3.4 and 4.1]{Sch} compares isogeny Selmer groups
with unramified classes by local conditions. In his global comparison
the unramified group is trivial at infinity. Here one descent permits
ramification at real places. Yoo and Yu \cite[Theorem 1.6]{YY} bound
$2$-Selmer ranks using semi-narrow class groups for an irreducible cubic,
whereas \eqref{curve} has rational $2$-torsion.
For relative Selmer groups in Frobenius extensions see
\cite[Theorem 1]{Moo}. Pouly \cite[proof of Theorem 2.1]{Pou} uses
Fisher's pairing on a space of dimension at most one. In our application
the relevant new space has dimension ten and disjointness from the dual
forces the pairing to vanish.

\paragraph{The simultaneous assertion.}
Yoshino \cite[Remark 3]{Y} already gives the class-number parity and
circular-unit signature defect. Breen, Varma and Voight
\cite[\S\S3--5]{BVV} compare number-field Selmer modules with class
groups. We use both field modules in the two elliptic descents for
\eqref{curve}. This determines the full Galois action on the subgroup
killed by two while the group of points stays fixed, for infinitely
many distinct $j$ over the same prescribed extension. Sections
\ref{constructive}--\ref{witnesses} also give a construction of the
lift that avoids global duality for elliptic curves.

\section{The isogenies and their local images}\label{localsection}

Set $a=-5U$, $b=4UV$ and
\[
  a'=-2a=10U,\quad b'=a^2-4b=9mU,\quad
  E'\colon Y^2=X(X^2+a'X+b').
\]
Here $25U=9m+16V$ and $(a')^2-4b'=64UV$. Both cubics have
distinct roots. Put $T=(0,0)$ and $T'=(0,0)$ on their respective curves.
The normalized maps are
\begin{align}
  \ph(x,y)&=(x+a+b/x,\ y(1-b/x^2)),\label{isog}\\
  \ps(X,Y)&=((X+a'+b'/X)/4,\ Y(1-b'/X^2)/8).\nonumber
\end{align}
Each sends the origin and the indicated point of order two to the origin.
Indeed substitution verifies the equations and the maps extend by properness.
The first coordinate has a double pole at each point in the kernel, hence
each map has degree two. They are homomorphisms since they preserve the
origin. They pull the invariant differentials back by factors $1$ and $2$,
respectively. Both composites are multiplication by two since in characteristic
zero homomorphisms of elliptic curves are determined by their differentials.

For any characteristic-zero field $F$, identify each order-two kernel
with $\mu_2$ using its unique nonidentity point. Under Kummer theory
the connecting maps into $F^\times/F^{\times2}$ are given by
\begin{equation}\label{kummer}
\begin{array}{c|ccc}
 &\text{ordinary affine point}&\text{point at }0& O\\ \hline
 \Kum_\ph\text{ on }E'(F)& X & b' &1\\
 \Kum_{\ps}\text{ on }E(F)&x& b&1
\end{array}
\end{equation}
where the middle column refers to the first coordinate. Indeed
$X=(y/x)^2$ and translation by $T$ takes $(x,y)$ to
$(b/x,-by/x^2)$, negating the square root. Above $T'$ the two
nonkernel roots of the $2$-division polynomial are interchanged by the
character of $b'$. For $\ps$ use the same calculation with the square
factor $4$ in the first coordinate and discriminant $16b$.

Write $C_\ph(F),C_{\ps}(F)$ for the two images. The kernel--cokernel
sequence for composition gives
\begin{equation}\label{coker}
0\to E(F)[2]\big/E(F)[\ph]\to E'(F)[\ps]\to C_\ph(F)
 \to E(F)/2E(F)\to C_{\ps}(F)\to0 .
\end{equation}
The map from $C_\ph(F)$ is induced by $\ps$.

\begin{lem}\label{product}
For a finite extension $F/\Q_p$ write $|\cdot|_F$ for the absolute value
with $|\varpi|_F$ the reciprocal of the residue cardinality. Then
\[
  |C_\ph(F)|\,|C_{\ps}(F)|=4|2|_F^{-1},\qquad
  |\OO_F^\times/\OO_F^{\times2}|=2|2|_F^{-1}.
\]
\end{lem}
\begin{proof}
By Mattuck \cite[p.~92]{Matt}, in the elliptic case credited there to E.~Lutz,
there is $H\le E(F)$ with $H\simeq(\OO_F,+)$ and $[E(F):H]<\infty$.
By the snake lemma the cokernel-to-kernel order ratio for multiplication
by $2$ is multiplicative in short exact sequences. The ratio is one for a finite
group and $|2|_F^{-1}$ for $\OO_F$. Apply \eqref{coker} using the two
rational kernels of order two. For units apply the same argument to the
logarithm on a sufficiently deep principal unit subgroup. Its image is
an additive ideal of $\OO_F$, and the kernel of squaring on all units is
$\{\pm1\}$.
\end{proof}

\subsection{The dyadic calculation}

\begin{lem}\label{dyadic}
Let $F/\Q_2$ be unramified of odd degree with valuation $v(2)=1$.
For any $P\in E(F)$ with $2P\ne O$,
\[
                 v(x(2P))<\min\{0,v(x(P))\}.
\]
Every torsion point on $E(F)$ is killed by two. The image $C_{\ps}(F)$
consists of all unit classes and $C_\ph(F)$ is the unramified line, including
the trivial class.
\end{lem}
\begin{proof}
Write $a=1+8A_0$, $b=4c$, $c=UV=1+4B_0$ with $A_0,B_0\in\OO_F$,
using $U,V\equiv3\bmod 8$. Suppose that $x=2r$ with $r$ a unit. Then
$w=y/x$ satisfies
\[
   rw^2=2r^2+(1+8A_0)r+2(1+4B_0).
\]
Thus $w\equiv1\bmod 2$, so set $w=1+2s$. Cancellation gives
$2r(s^2+s)=r^2+1+4A_0r+4B_0$, whence $r=1+2t$.
A second cancellation gives
\[
          r(s^2+s)=1+2t+2t^2+2A_0r+2B_0.
\]
Reducing would exhibit a root of $s^2+s+1$ in a residue field of odd
degree over $\FF$, a contradiction.

For $2P\ne O$ we have $xy\ne0$ and
$x(2P)=(x^2-4c)^2/(4y^2)$. If $v(x)\le0$, the numerator has
valuation $4v(x)$ and $v(y^2)\ge3v(x)$. If $v(x)>1$, the numerator
has valuation $4$ and $v(y^2)\ge v(x)+2\ge4$. These bounds prove the
strict inequality. A point with negative first-coordinate valuation cannot
have $y=0$, since the cubic term dominates. Repeated doubling would
therefore give infinitely many distinct points if a torsion point had
nonzero double.

For $E$ the valuation of any nonzero first coordinate is even. For
negative valuation the cubic term dominates, and for valuation $>1$
the equation gives even parity by the linear term for $v(x)>2$,
while $v(x)=2$ already has even parity. We excluded valuation one
above. The exceptional value $b$ has valuation two.

For $E'$ write the quadratic factor as
$(X+5U)^2-16UV$. If $v(X+5U)<2$, dividing this factor by the
square $(X+5U)^2$ gives a unit congruent to $1$ modulo $4$. For $X\ne0$
its class is the class of $X$. If $v(X+5U)\ge2$, allowing $X+5U=0$,
we have $X\equiv-5U\equiv1\bmod4$, also covering a zero of the
quadratic factor. The exceptional class $9mU$ has the same congruence.
For any unit $u\equiv1\bmod4$, the polynomial
$Z^2-Z+(1-u)/4$ has unit discriminant $u$. Its roots generate either
the trivial or the unramified quadratic extension. This proves inclusion
in the unramified line, which has order two. Lemma~\ref{product} shows
that both inclusions must be equalities.
\end{proof}

\subsection{Other places and the rational calculation}

At the real place all nonzero first coordinates on $E$ are positive
since the quadratic factor is positive for negative $x$. The two roots
of the quadratic factor on $E'$ are real, distinct and negative. Between
them $E'$ realizes a negative first coordinate. Thus $C_{\ps}(\R)$
is trivial and $C_\ph(\R)$ has both signs.

At a finite place away from $2,3,m,U,V$ both $b,b'$ are units and
$a,a'$ are integral. On each curve the cubic term dominates at negative
valuation and the linear term at positive valuation. Both images consist
of unit classes, and Lemma~\ref{product} gives equality on each side.
This argument includes primes of ramification of the field extension
away from the five indicated primes.

At an unramified place over $3$ of odd residue degree the argument on
$E$ is unchanged. On $E'$ the only possible odd valuation left by
dominance is $v(X)=1$ since $v(b')=2$. In that case the reduction of
$(Y/X)^2=X+10U+9mU/X$ would be $2$, a nonsquare. Again both images
are the unit classes.

\begin{prop}\label{base}
For every admissible pair we have
$\Sha(E/\Q)[2]=0$, $\dim_{\FF}\Sel_2(E/\Q)=3$ and
$E(\Q)\simeq\Z^2\oplus\Z/2\Z$. The two isogeny Selmer groups over $\Q$
have dimension two and are generated by classes of rational points.
\end{prop}
\begin{proof}
By definition the isogeny Selmer group consists of global square
classes in the indicated local images at every place. On $E$ the only
primes that can occur to odd valuation are $U,V$, since $b$ is a unit
at $m$. Positivity leaves the span of $U,V$. It is attained by $T$ and
$(U,6nU)$, giving $UV$ and $U$.

On $E'$ the only possibilities are in the span of $-1,m,U$.
At $V$, for $X\ne0$,
\[
                 4Y^2=X\big((2X+10U)^2-64UV\big).
\]
The term in parentheses cannot vanish. If $v_V(2X+10U)>0$, then
$X$ is a unit and the right side has valuation one, which is impossible.
Otherwise the parentheses give a square by Hensel's lemma, so $X$ is
a square locally. The class of $T'$ is also a square since
$m\equiv-25n^2$ and $U\equiv-9n^2$ modulo $V$. Each of $-1,m,U$
is a nonsquare at $V$, leaving exactly two independent possibilities,
attained by $T'$ and $(-U,12nU)$ with classes $mU,-U$.

The two isogeny kernels on the respective Tate--Shafarevich groups
vanish by Kummer theory, so $\Sha(E/\Q)[2]=0$ by composition.
The remaining two roots giving $2$-torsion would require $\sqrt{mU}$.
Thus \eqref{coker} gives $|E(\Q)/2E(\Q)|=4\cdot4/2=8$.
Kummer theory gives the same order for $\Sel_2(E/\Q)$.
Lemma~\ref{dyadic} and the Mordell--Weil theorem
\cite[finite basis theorem]{MilEC} now give the assertion.
\end{proof}

\section{Descent and the missing obstruction}\label{dsec}

Let $L,J$ satisfy the local hypotheses of Theorem~\ref{structure}. For
a number field $F$, $\Sha(E/F)$ is the kernel of localization from
$\HH^1(F,E)$ to $\prod_v\HH^1(F_v,E)$ using continuous Galois
cohomology, over all places. For an isogeny $u\colon C\to D$ over $F$,
$\Sel^u(C/F)$ is the preimage of this kernel under
$\HH^1(F,C[u])\to\HH^1(F,C)$. Kummer theory gives the exact sequence
\begin{equation}\label{global}
 0\longrightarrow D(F)/uC(F)\longrightarrow\Sel^u(C/F)
   \longrightarrow\Sha(C/F)[u]\longrightarrow0.
\end{equation}
Use $\Sel_2$ for $u=[2]$. Over $L$ abbreviate
\[
 S=\Sel^\ph(E/L),\qquad S'=\Sel^{\ps}(E'/L),\qquad D=\Sel_2(E/L).
\]
The following two subgroups of $L^\times/L^{\times2}$ will occur.
\begin{align*}
 \W&=\{[z]\mid L(\sqrt z)/L\text{ is unramified at every finite place}\},\\
 \V&=\{[z]\mid z\text{ is totally positive and }v(z)\in2\Z
                                \text{ at every finite place}\}.
\end{align*}

\begin{lem}\label{class}
We have $\W\simeq A_L\Dual$ and $\V\simeq A_L$ as $\FF[J]$-modules.
Neither has nonzero invariants.
\end{lem}
\begin{proof}
By Kummer theory and reciprocity there is a canonical isomorphism
\[
\W\simeq\Hom(\Cl^+(L),\FF),
\]
allowing ramification at infinity
\cite[Chapter V, Example 1.8(b), Theorems 3.5--3.6, 5.3 and 5.5]{MilCFT}.
It is equivariant by naturality. For a finite abelian $J$-module $C$,
$C[2]$ and $C/2C$ have the same composition factors. Indeed apply
multiplication by two to its $2$-primary subgroup and compare kernel and
cokernel by Jordan--Hölder. They are isomorphic by Maschke's theorem,
in general without a preferred isomorphism.

For $\V$, compare \cite[proof of Theorem 4.3.3]{BVV}. Write $L_+^\times$
for the totally positive elements, $U_+=\OO_L^\times\cap L_+^\times$ and
$I$ for the fractional ideal group. First use the smaller denominator in
\[
 D_+=\{z\in L_+^\times\mid (z)\in I^2\}/(L_+^\times)^2 .
\]
Sending $(z)=\mathfrak a^2$ to the narrow class of $\mathfrak a$ gives
an exact sequence $0\to U_+/U_+^2\to D_+\to A_L\to0$.
Surjectivity follows by choosing a positive generator of
$\mathfrak a^2$ for a narrow class of order dividing two. The kernel
of $D_+\to\V$ is $L^{\times2}/(L_+^\times)^2$. By weak approximation
and the kernel $\{\pm1\}$ of squaring this is the regular sign space
modulo the constant line.

The group $U_+$ is torsion-free. Dirichlet's logarithm map identifies
its real representation with the regular representation minus the
constant line. This identification exists over $\Q$ as well. In fact
the space of intertwining maps is given by rational linear equations,
and invertibility is open. Rational points are dense in that real
solution space. The reduction of any stable full lattice has the same
class modulo two. For nested lattices use the kernel and cokernel of
multiplication by two on the finite quotient as above, and in general
use an intersection. Hence $U_+/U_+^2$ is isomorphic to the augmentation
summand of the regular module. Since $|J|$ is odd, this is also the regular
module modulo its constant line. Cancellation in the two split sequences
for $D_+$ proves $\V\simeq A_L$.
Using a narrow ideal class directly on $\V$ would leave a sign ambiguity.

For every fractional ideal, the product of its conjugates is the extension
of its norm, a principal ideal with a positive rational generator. Thus
$eA_L=0$. Duality gives the same assertion on $A_L\Dual$.
\end{proof}

\begin{prop}\label{ident}
Inside the group of square classes, $S^0=\W$ and $(S')^0=\V$.
\end{prop}
\begin{proof}
The extension is totally real and every local degree is odd. At a single
place over an odd rational prime, the local square-class space is trivial
as a $J$-representation. Indeed restriction from $\Q_p$ is injective by
the odd-degree norm and both spaces have dimension two. Every global
class in the new part therefore has zero localization at such a place.
This applies at $m,U,V$ and, if necessary, at $3$.

At all other odd places both images are the classes of even valuation,
by Section~\ref{localsection}. This is the unramified subgroup at an odd
prime. Above $2$, Lemma~\ref{dyadic} gives precisely the unramified
subgroup on $E'$ and the classes of even valuation on $E$. At infinity
only the latter side has a positivity condition. This proves the
inclusions $S^0\subseteq\W$ and $(S')^0\subseteq\V$. Conversely
Lemma~\ref{class} puts $\W,\V$ in the new part. Their localizations
vanish at the indicated single places, and the same exact local images
give the required conditions everywhere else.
\end{proof}

For abelian $J$ the next lemma also follows from the reflection
bound of Taylor and Oriat. We use \cite[Corollary 5.4.3]{BVV},
which attributes the bound to \cite[p.~157]{Tay} and
\cite[Th\'eor\`eme 2]{Ori}. Indeed, when the ordinary class number is odd,
the excess of narrow over ordinary multiplicity for a simple module $W$
is its multiplicity in $A_L$. The bound for $W$ and $W\Dual$ says that
the sum of these two multiplicities is at most one. We give the
argument in unit classes to exhibit the two spaces used in descent.

\begin{lem}\label{disjoint}
If $J$ is abelian and the ordinary class number is odd, then
$A_L\oplus A_L\Dual$ is multiplicity-free. Its two summands have
disjoint supports.
\end{lem}
\begin{proof}
For $z\in L^\times$ of even valuation at all finite places write $(z)=\mathfrak a^2$.
Since $\Cl(L)$ has odd order, $[\mathfrak a]^2=1$ forces $\mathfrak a=(b)$,
so $z/b^2$ is a unit. This applies to $\W$ by unramifiedness. A class in
$\W\cap\V$ is unramified at finite places and split at all real places.
The ordinary class group has no quotient of order two, so the intersection
is zero. Now $\OO_L^\times/\OO_L^{\times2}$ is the regular representation.
To see this apply the lattice argument above to the units modulo torsion,
and include the constant summand $\{\pm1\}$, which injects modulo squares
since $L$ is real. See also \cite[Lemma 4.1.1]{BVV}. A commutative
semisimple group algebra is a product of fields, so its regular module
contains each simple exactly once. Apply Lemma~\ref{class}.
\end{proof}

\subsection{The lifting step}

The sequence $0\to E[\ph]\to E[2]\xrightarrow{\ph} E'[\ps]\to0$
induces an exact sequence
\begin{equation}\label{fseq}
 E(L)[2]\to E'(L)[\ps]\longrightarrow S\longrightarrow D
                                \xrightarrow{\pi} S'.
\end{equation}
The map into $S$ is the connecting map for $\ph$. Local compatibility
follows by factoring $[2]$. In particular a class of $\HH^1(L,E[\ph])$
whose image lies in $D$ already has trivial image in every
$\HH^1(L_w,E)$, exactly the condition defining $S$. The term
$E'(L)[\ps]$ has trivial action. Applying $1-e$ thus gives an injection
$S^0\to D^0$ with quotient a submodule of $(S')^0$.

The following criterion is a representation-theoretic corollary
of the isogeny pairing. Apply Fisher \cite[Proposition 4.1(i),(iii)]{FG}
to $\ps\colon E'\to E$. The pairing is on $S'$, and its radical is
the image of $\Sel_2(E/L)$ because $E$ is the target of $\ps$.
The two curves and the isogeny descend to the base and the extension
is normal. The proof below also explains the correction by a point.

\begin{prop}\label{lift}
For a degree-two isogeny defined over the base of any odd Galois
extension of number fields, in the notation of \eqref{fseq}, assume
\[
             \Hom_{\FF[J]}((S')^0,((S')^0)\Dual)=0.
\]
Then $0\to S^0\to D^0\to (S')^0\to0$ is split exact.
\end{prop}
\begin{proof}
Pull the Cassels--Tate pairing on $\Sha(E'/L)$ back to $S'$ using
\eqref{global}. Its values lie in $(\Q/\Z)[2]\simeq\FF$. It is
$J$-invariant. Indeed the origin polarization is defined over the base,
and transporting cocycles and local trivializations by any $g\in J$
permutes the summands in the definition of the pairing and preserves
the local Brauer invariants. For the definition using local invariants, see \cite[\S3.1]{PS}.
For equivariance see \cite[Proposition 4.1(iii)]{FG}.
See also \cite[\S3]{F2}.

Take $s'\in(S')^0$. It is orthogonal to the invariant part by averaging,
and to $(S')^0$ by the Hom hypothesis. Write $x$ for its image in
$\Sha(E'/L)[\ps]$. The surjection in \eqref{global} shows that $x$ is
orthogonal to \emph{all} of $\Sha(E'/L)[\ps]$. By the image theorem for
isogenies \cite[Theorem 3]{F1}, or \cite[Theorem 3.1(ii)]{F2}, there is a
$y\in\Sha(E/L)$ with $\ph y=x$. No finiteness of either
Tate--Shafarevich group is required. Then $2y=\ps x=0$.

Lift $y$ to $z\in D$. By naturality $s'-\pi z=\Kum_{\ps}P$ for some
$P\in E(L)$. Since $\pi\Kum_{[2]}P=\Kum_{\ps}P$, adding
$\Kum_{[2]}P$ to $z$ corrects the lift. Apply $1-e$ to obtain a lift
in $D^0$. The splitting follows from Maschke and need not be canonical.
\end{proof}

\enlargethispage{\baselineskip}
In the indexing of \cite[Theorem 2.1(i) and Lemma 2.2]{F2}, $S_1'=S'$
and $S_2'=\pi(D)$, whereas the unprimed $S_2$ uses the $2$-Selmer
group of $E'$. Proposition~\ref{lift} determines the required image
on the new summand. It makes no assertion about the next pairing in
the filtration.

\subsection{Invariants and points}

Restriction identifies the Selmer group over $\Q$ with the invariants
over $L$, for each of the three descents. Indeed corestriction preserves
the local conditions. After localization it sums the transfers from the
places above the base place. The transfer of a connecting class is the
connecting class of the sum of the conjugate points, as one sees by
summing conjugate preimages before taking the coboundary. This includes
the sum over real places. The two compositions are multiplication by the
degree downstairs and the group sum upstairs, hence respectively the
identity and $e$ on these groups.

\begin{proof}[Proof of Theorem~\ref{structure}]
Lemmas~\ref{class} and \ref{disjoint}, Propositions~\ref{ident}
and \ref{lift}, and \eqref{fseq} prove the module assertions.
The dimension of the invariants follows from Proposition~\ref{base}.
In particular the bound on $D^0$ uses only \eqref{fseq} and semisimplicity.

For the rank implication in prime degree see Mazur and Rubin
\cite[Lemma 7.2]{MRt}. In odd cyclic degree Ouyang and Xie
\cite[Notation 3.3 and Lemma 3.4]{OX2} bound the rank gain using the
least Selmer multiplicity in each nontrivial cyclotomic factor.
For abelian $J$ one may apply this bound to each cyclic quotient cut
out by a character, using restriction for subgroups as above.
We give the lattice argument and then account for torsion.

Let $B$ be the free quotient of $E(L)$ by its torsion. By Mordell--Weil
it is a finite-rank lattice. The module $B/2B$ is a quotient of
$E(L)/2E(L)$, hence a subquotient of $D$. Suppose $J$ is abelian and
a nontrivial character occurs in $B\otimes\Q$ after scalar extension.
All its rational conjugates occur. Over the integers of an unramified
extension of $\Q_2$ containing the roots of unity of order the exponent
of $J$, the character projectors are integral, since $|J|$ is odd.
Their reductions are distinct primitive character projectors over the
residue field. Each nonzero summand is free and remains nonzero on
reduction. Consequently every simple constituent from this rational orbit
occurs in $D^0$. The missing-constituent assumption rules this out.
For $|J|=p$ prime one can instead use the irreducibility over $\Q$ of
$\Phi_p$ and the bound $\dim D^0\le 2\dim A_L$.

Thus $J$ acts trivially on $B$. By Lemma~\ref{dyadic}, $E(L)_{\rm tors}$
is killed by two, and $\sqrt{mU}$ cannot belong to an odd degree extension.
Consequently the torsion is exactly $\{O,T\}$. For any $P\in E(L)$ the map
$g\mapsto gP-P$ is now a homomorphism from an odd order group to
$\{O,T\}$, so it vanishes. This proves equality of the actual groups
of points. The image of $E(L)/2E(L)$ in $D$ is then the full invariant
part, by Proposition~\ref{base}. Therefore $D^0$ maps isomorphically to
$\Sha(E/L)[2]$ by \eqref{global}, proving the final assertion.
\end{proof}

\section{The field of conductor 311}\label{fieldsec}

Set $q=311$, $g=17$, $\zeta=\exp(2\pi i/q)$, $F=\Q(\zeta)$.
Our generator $g$ has order $310$ modulo $q$, as is checked by testing
the exponents $310,155,62,10$. Let $H=\langle g^{31}\rangle$.
Then $K=F^H$ is totally real since $-1\in H$. Its discriminant is
$q^{30}$ by total tame ramification at $q$ and no other ramification.
For a rational prime $\ell\ne q$, the Frobenius in $G$ is induced
by $\zeta\mapsto\zeta^\ell$. Since $|G|=31$ we have
\begin{equation}\label{inert}
        \ell\text{ is inert in }K
             \quad\Longleftrightarrow\quad \ell^{10}\not\equiv1\pmod{311}.
\end{equation}
For $2,3,11,9227,14411$ the residues are $91,270,32,195,18$.
In particular $(11,24)$ is an example, and the prime $311$ is covered
by the good-prime computation in Section~\ref{localsection} for all the
triples considered in Theorem~\ref{main}.

\subsection{An index computation}

Use the real cyclotomic unit and its norm
\[
  \epsilon=\zeta^{-8}\frac{1-\zeta^{17}}{1-\zeta}
           =\sum_{k=-8}^8\zeta^k,\qquad
  u=\N_{F^+/K}(\epsilon).
\]
It is a unit since the numerator and denominator generate the same ideal.
Write $C=\langle-1,\sigma^i u:0\le i<31\rangle$.

\begin{lem}\label{index}
The index of $C$ in $\OO_K^\times$ is the ordinary class number $h_K$.
\end{lem}
\begin{proof}
Take representatives $H_+=\{g^{31j}:0\le j<5\}$ modulo sign in $H$ and set
\[
   L_i=\sum_{h\in H_+}\log |1-\zeta^{g^i h}|.
\]
Then $\log|\sigma^i u|=L_{i+1}-L_i$ with indices modulo $31$.
For a nontrivial character $\chi$ of $G$, also regarded as a primitive
even character modulo $q$, we have
\[
 \sum_i \chi(\sigma)^i L_i
     =\tfrac12\sum_{a=1}^{q-1}\chi(a)\log|1-\zeta^a|
     =-\tfrac12\tau(\chi)L(1,\bar\chi),
 \qquad \tau(\chi)=\sum_{a=1}^{q-1}\chi(a)\zeta^a .
\]
Indeed expand the logarithm with $\zeta^a$ replaced by $r\zeta^a$,
$0<r<1$, use the character sum for each cosine (the character is even),
and take the Abel limit. Orthogonality gives $|\tau(\chi)|=\sqrt q$.

Up to reversing column indices the log matrix of the $31$ conjugates
is circulant. The eigenvalue on the constant line is zero. On the other
characters the absolute eigenvalues are
$|1-\chi(\sigma)|\sqrt q\,|L(1,\bar\chi)|/2$. They are nonzero by
the factorization $\zeta_K(s)=\zeta_{\Q}(s)\prod_{\chi\ne1}L(s,\chi)$
and the analytic class number formula. The absolute value of each
cofactor is the product of those absolute eigenvalues divided by $31$,
since the adjugate of the circulant is the product of its nonzero
eigenvalues times the constant projector. The product of the $31$
conjugate units is a sign, so omitting any one gives generators modulo
torsion. As $\prod_{\chi\ne1}|1-\chi(\sigma)|=31$, their regulator is
\[
 R(C)=\left(\frac{\sqrt q}{2}\right)^{30}
                  \prod_{\chi\ne1}|L(1,\chi)|=h_K R_K .
\]
The last equality uses $31$ real embeddings, two roots of unity and the
discriminant above \cite[Theorem 1.2.14]{Sh}. Both unit groups contain
the torsion. This proves the index formula.
\end{proof}

\subsection{Two measurements of the same unit}

The following exact calculations are short enough to reproduce by
the algorithms in Appendix~\ref{append}. Write $[a]_q$ for the least
positive representative of a nonzero residue. For $0\le i<31$ put
$a_{ij}=[g^{i+31j}]_q$ and
\begin{align}
 s_i&=\sum_{j=0}^4\left\lfloor g a_{ij}/q\right\rfloor\bmod2,\label{signcol}\\
 z_i&=\prod_{j=0}^4\sum_{k=-8}^8 64^{ka_{ij}}\ \in\F_{1867}^\times,
     &(-1)^{r_i}&=z_i^{933}.\label{redcol}
\end{align}
Here $s_i$ records negativity of $\sigma^i u$. Indeed the corresponding
factor at $a$ is $\sin(g\pi a/q)/\sin(\pi a/q)$, unchanged upon replacing
$a$ by $q-a$. The prime $1867$ admits $64$ of order $311$, so
\eqref{redcol} is reduction at the place given by $\zeta\mapsto64$
followed by its quadratic character. In particular every square of a unit
is killed by the latter measurement.

Let $\mathcal R=\FF[X]/(X^{31}-1)$. Identify $X$ with the left action
of $\sigma$. On the unit side take $X^j\mapsto[\sigma^j u]$.
For the output of either measurement, take coordinate $i$ by applying
$\sigma^{-i}$ before measuring. Thus a column for $\sigma^j u$ has
entries $s_{j-i}$ or $r_{j-i}$. The maps on $\mathcal R$ are
multiplication by
\[
            S_*=\sum_i s_{-i}X^i=f_{420649082},\qquad
            R_*=\sum_i r_{-i}X^i=f_{1335937242}.
\]
The subscript distinguishes these polynomials from the Selmer group $S$.
One finds in $\FF[X]$
\begin{equation}\label{gcd}
 \gcd(R_*,X^{31}-1)=1,\qquad
 \gcd(S_*,X^{31}-1)=f_{1561}=f_{47}f_{59}.
\end{equation}
The first identity makes the $31$ conjugates independent modulo squares
in the full unit group. They form a basis by Dirichlet's theorem. Thus the
finite quotient by $C$ has odd order, and $h_K$ is odd by Lemma~\ref{index}.
This parity argument is independent of the signature rank calculation.

Consider the exact sequence of signs
\[
  \OO_K^\times/\OO_K^{\times2}\ \longrightarrow\
  \{\pm1\}^{31}\ \longrightarrow\ \Cl^+(K)
                 \ \longrightarrow\ \Cl(K)\ \longrightarrow0.
\]
For the middle map use any element of the prescribed signs and take its
principal ideal in the narrow group. Since $h_K$ is odd, the cokernel of
the first map is precisely $A$. Consequently $A\simeq\mathcal R/(S_*)$.
All six nonconstant-character factors have degree five since the order
of $2$ modulo $31$ is five. The factorization and reciprocity check in
Appendix~\ref{append} prove \eqref{module}. Using the direct signs $s_i$
with the same polynomial convention would give the reciprocal product
$f_{1219}=f_{61}f_{55}$ instead.

As a check, the doubled-angle convention in \cite[pp.~164--165]{Y} gives
$d_i=s_{i+22}$ since $17^{22}\equiv2\bmod311$. The matrices
$(d_{i+j})$ and $(d_{i-j})$ both have rank $21$ and their vertical
concatenation has rank $31$. Thus $\rho_K=10$ and $\mu_K=0$, agreeing
with \cite[Theorem 1, its corollary, Lemma 4 and Remark 3]{Y}. The same
remark gives a degree-$31$ field of conductor $116933$ with
$\rho=\mu=10$ and even class number. A signature defect alone cannot
supply the parity input.

\begin{proof}[Proof of the algebraic assertions of Theorem~\ref{main}]
All local hypotheses of Theorem~\ref{structure} hold by \eqref{inert}
and the inertness assumption. Equation~\eqref{gcd} and Lemma~\ref{index}
give odd ordinary class number and $\dim A=10$. Thus $\dim D=3+20=23$.
The new part has dimension $20<30$. Theorem~\ref{structure} and
Proposition~\ref{base} give all the claimed equalities and
\eqref{module} specifies the action.
\end{proof}

\section{Infinitely many distinct curves}\label{primes}

First allow a different residue class for $n$. Compare Wright's choice
of primes in \cite[\S5]{Wri}. Here the primes congruent to $11$ modulo
$7464=24\cdot311$ have positive relative density by the prime number
theorem for arithmetic progressions. Apply Tao--Ziegler
\cite[Theorem 1.3]{TZ} to this set with the polynomials
\[
                  0,\qquad 16(7464t)^2,\qquad25(7464t)^2 .
\]
They vanish at zero. This gives infinitely many progressions with
$t>0$. Use the initial prime for $m$ and put $n=7464t$. All three
primes are $11$ modulo $311$, so \eqref{inert} applies.

To impose the residue class of the sample we need a separate argument.

\begin{prop}\label{progression}
Let $Q$ be a positive multiple of $120$ and let $0\le c<Q$.
Suppose
$\gcd(a(a+16c^2)(a+25c^2),Q)=1$.
There are infinitely many positive pairs $(m,n)\equiv(a,c)\pmod Q$
for which $m,m+16n^2,m+25n^2$ are prime.
\end{prop}
\begin{proof}
For $i=0,16,25$ use $P_i(y)=Qy^2+i(c+Qy)^2$.
All the polynomials and all pairwise differences have degree two.
This verifies the full-degree condition in the second assertion of
\cite[Theorem 1.3(2), version 3]{MTW}. We use the corrected statement
of 16 November 2026. Its second estimate requires each polynomial to
have the full degree, in addition to the condition on differences.
Omitting the common term $Qy^2$ would give $P_0=0$ and violate this
requirement. The absolute error in the outer variable is essential
for the restriction below.

Let $N$ be large. With error exponent $4$, take $B$ as in that
estimate for the fixed system of polynomials. For
$Z=(\log N)^B$, the cited result gives
\[
 \frac1{N^2}\sum_{x\le N^2}
 \left|\frac1N\sum_{y\le N}\prod_i\Lambda(x+P_i(y))
             -\prod_{p\le Z}\beta'_p(x)\right|\ll_Q(\log N)^{-4},
\]
where the sums range over positive integers, $\Lambda$ is the von
Mangoldt function, and
\[
 \beta'_p(x)=(1-1/p)^{-3}\left(1-
   \frac{\#\{y\bmod p:\prod_i(x+P_i(y))=0\bmod p\}}p\right).
\]
The bound for the sum of absolute errors remains valid on any subset
of $x$. Restrict to $N^2/2<x\le N^2$ with $x\equiv a\bmod Q$.
For the finitely many $p\nmid Q$ dividing some leading coefficient,
also exclude $x\equiv-P_i(0)\pmod p$ for each $i$. We retain
$\gg_Q N^2$ choices by the Chinese remainder theorem since $p\ge7$
and at most three residues are forbidden at such a prime.

For $p\mid Q$, the root count is zero. At any other prime none of the
three polynomials $x+P_i$ vanishes identically modulo $p$ and together
they have at most six roots. By Mertens' estimate for the sum of prime
reciprocals and convergence of $\sum_p p^{-2}$ we obtain uniformly
\[
     \prod_{p\le Z}\beta'_p(x)\ \ge\
     \prod_{7\le p\le Z}(1-6/p)\gg_B(\log\log N)^{-6}.
\]
Thus the weighted count on the restricted set is
$\gg_Q N^3/(\log\log N)^6$. For fixed $y$ each expression is a translate
of $x$ and is $O_Q(N^2)$. There are $O_Q(N\log N)$ proper prime powers
in that range, by summing the elementary bound for each exponent
$\ge2$. Their total contribution is $O_Q(N^2\log^4 N)$, negligible.
The remaining nonzero weights give three primes. The map
$(x,y)\mapsto(m,n)=(x+Qy^2,c+Qy)$ is injective and $m$ is unbounded.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Take $Q=37320$, $a=11$, $c=24$. The three corresponding residues
are $11,9227,14411$, prime to $Q$ and inert by \eqref{inert}.
The earlier argument with $n=7464t$ cannot give this class,
since $7464$ divides $37320$ but does not divide $24$.
Since $24$ and $311$ divide $Q$, these congruences give both
admissibility and inertness for all pairs from Proposition~\ref{progression}.

For geometric distinctness we use Zywina's argument \cite[\S4]{Z}.
The invariants of \eqref{curve} give
\[
  \Delta=2304mU^3V^2,\quad c_4=16U(13m+100n^2),\quad
  j=\frac{16(13m+100n^2)^3}{9mV^2}.
\]
The cubic base in the numerator is a unit at $3$ because $3\mid n$.
Its residues at $m$ and $V$ are $100n^2$ and $-225n^2$ respectively,
both nonzero. The reduced denominator therefore recovers $m,V$
and then $n>0$. Thus distinct pairs give distinct $j$-invariants.
\end{proof}

\section{A second proof over the fixed field}\label{constructive}

We give a proof of the lifting step in Theorem~\ref{main} by writing
a class in the quadratic algebra of the two nonzero roots. The proof
also explains how to give local points on the covering. It uses no
global duality theorem for elliptic curves. We first specify the unit
classes without invoking the reciprocity isomorphism of Lemma~\ref{class}.

\subsection{Positive and primary units}

Write $\mathcal U(v)=\prod_i(\sigma^i u)^{v_i}$ for $v\in\mathcal R$ with exponents
represented by $0,1$. Use $v^*(X)=v(X^{-1})$. Let
\[
 P=f_{2146105544},\qquad P^*=f_{320821246}.
\]
The checks in Appendix~\ref{append} give
$P^2=P$, $PP^*=0$ and $P\mathcal R=\ker S_*$.
An integral unit is called primary if it is a square modulo four.

\begin{lem}\label{reflection}
For all $v\in\mathcal R$,
\begin{align*}
 \mathcal U(v)\text{ is totally positive} &\ \Longleftrightarrow\ Pv=v,\\
 \mathcal U(v)\text{ is primary} &\ \Longleftrightarrow\ P^*v=v
              \ \Longleftrightarrow\ \mathcal U(v^*)\text{ is totally positive}.
\end{align*}
The two spaces have dimension ten each and intersect trivially in
unit square classes.
\end{lem}
\begin{proof}
The first statement follows from the sign computation. For the second
we give a direct version of Yoshino's calculation \cite[Theorem 1 and
Lemma 4]{Y}. For a primitive $311$th root $z$ put
\[
 T(z)=\sum_{j=0}^{16} z^{303+j},\qquad \beta(z)=\sum_{j=0}^{310}jz^j .
\]
Then $(z-1)\beta(z)=311$ by the geometric sum. Consequently
\[
 T(z)^2(311+2\beta(z^{17}))=T(z^2)(311+2\beta(z)).
\]
Indeed substitute $311+2\beta(z)=311(z+1)/(z-1)$ and cancel.
Modulo four we obtain
\[
 T(z)^2\equiv T(z^2)\big(1+2\beta(z)+2\beta(z^{17})\big).
\]
The coefficients after the factor two add modulo two in products.

For $w\in\OO_K^\times$, primarity is equivalent to
$w^2\equiv \sigma^{22}w\bmod 4\OO_F$, where $F=\Q(\zeta)$ as in
Section~\ref{fieldsec}. The automorphism induced by $2$ is squaring
modulo two on all of $\OO_F=\Z[\zeta]$. Squaring a congruence modulo
two gives a congruence modulo four. Conversely the discrepancy divided
by four lies in $K\cap\OO_F=\OO_K$, and applying $\sigma^9$ gives
$w\equiv(\sigma^9w)^2\bmod4\OO_K$. Since two is inert, the same
test works at the dyadic completion. A local square root modulo four
can first be approximated modulo two by a global integer.

The powers $\zeta,\ldots,\zeta^{310}$ form an integral basis of $\OO_F$,
obtained by multiplying the power basis by a unit. In the additive
correction for $\sigma^i u$ the coefficient of $\zeta^x$ for $x\ne0$
is the reduction modulo two of
\[
   \sum_{j=0}^4\big([183^{i+31j}x]_q+[183^{i+31j+1}x]_q\big).
\]
There is no constant coefficient. Since $183g\equiv1\bmod q$, this
entry for $x=g^r$ equals $s_{r-i-1}$. In fact for
$t=[183^{i+31j+1}x]_q$ the parity of $t+[gt]_q$ equals that of
$\lfloor gt/q\rfloor$, which is unchanged on negating the residue.
For the word $v$ we have obtained the coefficient of $X^{r-1}$
in $vS_*^*$. This vanishes for all $r$ precisely when $P^*v=v$.
Use \eqref{gcd} and $PP^*=0$ to finish.
\end{proof}

Since $h_K$ is odd, even valuation everywhere finite reduces a class
to a unit. The local test of Lemma~\ref{dyadic} identifies the
unramified unit classes with the primary ones. Indeed the class
of $5$ is the nontrivial unramified class, and both $1$ and $5$
are primary. Thus $\V=P\mathcal R$ and $\W=P^*\mathcal R$ in the basis
of $u$. Both projectors have even weight. At each inert odd prime the
residual quadratic character has the same value on all conjugates of
$u$, so these words are local squares. These facts give
Proposition~\ref{ident} for $K$ directly.

\subsection{Two explicit norm equations}

We use the letter $C$ for either $E$ or $E'$ and $C'$ for its partner.
Let $f$ be the corresponding map in \eqref{isog}. The following
construction also works after a common positive squarefree twist prime
to $2\cdot311 N_E$ with $N_E$ the conductor of $E$, congruent to $1$ modulo $8$ and supported at inert
primes. Compare the twist invariance of the new $2$-Selmer group in
\cite[Proposition 7.3(ii)]{MRt} and \cite[Theorem 4.4(3)]{OX2}.
We need no splitting at the original bad odd primes.

\begin{prop}\label{directlift}
On the new parts, the two sequences
\[
\begin{aligned}
0&\longrightarrow\W\longrightarrow\Sel_2(E/K)^0
                            \longrightarrow\V\longrightarrow0,\\
0&\longrightarrow\V\longrightarrow\Sel_2(E'/K)^0
                            \longrightarrow\W\longrightarrow0
\end{aligned}
\]
are exact. Each class on the right has a unique lift in the sum of
the corresponding simple summands. These assertions also hold after
the twists just specified.
\end{prop}

Let $D=mU$ for the first row and $D=UV$ for the second. The two
nonzero roots of the relevant cubic are defined over $L=K(\sqrt D)$,
since the quadratic discriminants are respectively $9mU,64UV$ up
to the square of the twist. In both cases $D=pr$ for distinct odd
inert primes, $p,r\equiv3\bmod8$. Use the action of $G$ on $L$
fixing $\sqrt D$. We will lift any unit word in the image of the
projector $e=P$ for the first row, $e=P^*$ for the second.

\begin{lem}\label{unitnorm}
For every $v\in e\mathcal R$ there is a unit $\eta\in\OO_L^\times$
with $[\N_{L/K}\eta]=[\mathcal U(v)]$ whose square class is fixed by $e$.
\end{lem}
\begin{proof}
We include the norm calculation to specify all auxiliary factors.
For roots of unity of order prime to $17$ use
$c(z)=z^{-8}\sum_{a=0}^{16}z^a$. At nontrivial such roots this
is a unit, by the geometric sum and the inverse multiplier.
Take primitive roots $\xi_p,\xi_r$ and, for $z$ of order $311$, set
\[
 B_\pm(z)=c(z^p)c(z^r)
    \prod_{\substack{i\bmod p,\ j\bmod r\\(i/p)(j/r)=\pm1}}
        c(z\xi_p^i\xi_r^j)
\]
with Legendre symbols. For $\ell=p,r$,
$\prod_{i\bmod\ell}c(t\xi_\ell^i)=c(t^\ell)$ at the arguments in
use. This follows by multiplying $1-t\xi_\ell^i$ over the lifts,
permuting them by $17$ in the numerator, and observing that the
product of the $\ell$th roots is one. Applying this twice and removing
the two zero-index lines gives
\[
 B_+(z)B_-(z)=c(z)c(z^p)c(z^r)c(z^{pr}).
\]
This is a form of the distribution relation for circular units
\cite[(2.3)]{Ku}, with a scalar included to clear denominators.

Take the product of each $B_\pm$ on the five representatives
$z=\zeta^{g^{31j}}$, $0\le j<5$. Inversion of $z$ leaves $B_\pm$
unchanged, since $c(t^{-1})=c(t)$ and both Legendre symbols change
sign under simultaneous negation. Thus the group fixing $K$ on the
$311$th roots preserves the two products. On the other two levels
the products are interchanged exactly when the product of the
two quadratic characters is negative. The two quadratic Gauss sums
square to $-p,-r$, respectively, so their product transforms in this
character and squares to $D$. This exhibits the products as conjugate
units in $L$.

Write $\sigma_\ell$ for the automorphism induced by $\ell$ on $K$.
Their norm in unit square classes is
$(1+\sigma_p)(1+\sigma_r)[u]$. Each operator $1+T$ here is invertible
on the augmentation summand because $T$ has order $31$ and
\[
   (1+T)\sum_{j=0}^{14}T^{2j+1}=1+\sum_{s\in G}s .
\]
Apply the two inverses and the coefficients of $v$ to the first
unit, using products of conjugates. Project once more by $e$,
even if the word was already projected. The norm class is unchanged
by that last projection.
\end{proof}

\subsection{The cocycle and the single correction}

\begin{proof}[Proof of Proposition~\ref{directlift}]
Write $R_1,R_2$ for the two points of order two of nonzero first
coordinate on $C$. They form a permuted basis of $C[2]$. Their sum
is the generator of $C[f]$ and both project to the generator of the
other kernel. Index the two embeddings of $L/K$ by the two points,
and choose square roots $s_i$ of the corresponding images of the unit
$\eta$ from Lemma~\ref{unitnorm}. Put
\begin{equation}\label{crossed}
 z(\gamma)=\sum_{i=1}^2 b_i(\gamma)R_i,\qquad
       \gamma s_{\gamma^{-1}i}=(-1)^{b_i(\gamma)}s_i .
\end{equation}
This continuous cocycle projects to the quadratic character given
by $s_1s_2$, hence to the prescribed class. The cocycle law follows
by composing permutations and signs. Changing the roots adds a
coboundary, and multiplication of units adds the classes. The
construction is natural under $G$, so the class lies in the block $e$.

At a good odd place the root field and the square roots of units
are unramified. The local Kummer image for doubling is the whole
unramified subgroup. For the inclusion, division by two on the good
model is finite étale, so division points are defined over unramified
extensions. Compare \cite[Theorem 1.2]{St}. For equality, the
unramified cohomology is the cokernel of Frobenius minus one on the
geometric $2$-torsion. It has the order of the kernel, hence of the
local $2$-torsion. The local points modulo doubling have this same
order by reduction and divisibility in the formal group.
At a bad odd prime there is one place and its square-class group is
fixed. The two constant lines in the sequence of $C[2]$ show that
$\HH^1(K_w,C[2])$ has no new summand. Thus the restriction is zero.

At each remaining place choose a local $[2]$-Kummer class with the
prescribed projection, by using a point realizing that projection for
the dual of $f$. The difference from $z$ is the image of a local square
class along $C[f]$. The local image for $f$ maps into the doubling
Kummer group by composition. We may project the choices and the
differences by $e$ on the direct sum over places above a rational
place. The projection of a local Kummer class is still Kummer.

For $C=E$ the real image for $f$ is all signs. It remains to correct
the dyadic difference. Put $K_2=K_w$ for $w\mid 2$, and write
$\kappa$ for its residue field. On units consider the additive
coordinate
\begin{equation}\label{dycoord}
       d(y)=(y^{2^{31}-1}-1)/2\bmod 2\ \in\kappa .
\end{equation}
Its kernel consists precisely of the primary units. In one direction,
a square of a unit raised to the indicated odd power is $1$ modulo
four, as is every primary unit raised to that power. In the other,
$y^{2^{31}-1}\equiv1\bmod4$ exhibits the square root
$y^{-(2^{30}-1)}$ modulo four. Surjectivity follows by taking $1+2x$.
This is equivariant, and $\kappa$ is the regular module by the normal
basis theorem. The valuation and the unramified line are both fixed.
Therefore $P$ cuts out a space of dimension ten in the dyadic square
classes. The global positive units in $\V$ inject into this space by
Lemma~\ref{reflection}, so they fill it. Add the character of one of
these units along $C[f]$ to cancel the difference. It creates no new
condition elsewhere.

For $C=E'$ the dyadic image for $f$ contains all units. The new
part of the valuation is zero. At the real places the remaining
difference lies in the $P^*$-part of the sign space. The signatures
of $\W$ inject into that part by Lemma~\ref{reflection} and fill it
by dimension. One character along $C[f]$ corrects all the real places
at once and preserves the finite conditions.

In either case we have a Selmer lift in the required block. The
sequence on the left is exact by \eqref{fseq} and the corresponding
sequence for the dual. Its kernel at the middle term has disjoint
support from the chosen block, proving uniqueness there.

Since $-1$ acts trivially on $2$-torsion, twisting preserves the
kernels and maps on $2$-torsion. The twist is trivial at $2$ and
infinity. At common good odd places the local conditions are
unramified. The odd primes of bad reduction before or after twisting
are all inert. There the filtration by constant lines gives zero new
local cohomology as above. Thus both sequences are unchanged.
\end{proof}

Together with the remainder of the proof of Theorem~\ref{structure},
the first row proves Theorem~\ref{main} independently of
Proposition~\ref{lift}. In particular the upper bound excluding new
points precedes the lifting calculation in either proof.
No nondegeneracy at level four follows from Proposition~\ref{directlift}.

\section{Explicit local witnesses for the first row}\label{witnesses}

We give details of a second way to perform the local check for $E$.
It is useful for formal verification since it works with functions of
coordinates even at the exceptional fibers. In this section $D=a^2-4b$
includes the factor $9$, and $F$ is a completion of $K$. Write
\[
  Q=F[\delta]/(\delta^2-D),\qquad
  \alpha=(-a+\delta)/2,\quad \beta=(-a-\delta)/2.
\]
We use the two evaluations of $Q$ given by a choice of square root and
its negative even if $Q$ is split. Let $u_0$ denote the local image of
the unit constructed above, allowing multiplication by a scalar unit
of $K$ when making the global correction.

\begin{lem}\label{criterion}
Write $v=\N u_0$. Suppose there is a nonzero $d\in F$ in the image
$C_\ph(F)$ for which either $d u_0$ is a square in $Q$ or
\begin{equation}\label{quadtest}
     x=t^2 v,\qquad d u_0(x+a/2+\delta/2)\in Q^2
\end{equation}
for some $x,t\in F$. Here $Q^2$ includes nonunit squares. Then the
cocycle \eqref{crossed} of $u_0$ is locally Kummer.
\end{lem}
\begin{proof}
A scalar $d$ adds the character of $d$ along the kernel line. Its
local image is Kummer by the hypothesis on $d$. Replace $u_0$ by
$d u_0$ and $t$ by $t/d$, reducing to $d=1$. In the square case use
the square root in $Q$ in the cocycle construction. Otherwise write
$u_0(x+a/2+\delta/2)=w^2$. If $u_\pm=s_\pm^2$ are the two values of
$u_0$, take
\[
          X=t s_+s_-,\qquad Y=w_-/s_-,\qquad Z=w_+/s_+ .
\]
Then $Y^2=X^2-\alpha$ and $Z^2=X^2-\beta$. The point
\[
   H=\big((X+Y)(X+Z),-(X+Y)(X+Z)(Y+Z)\big)
\]
lies on $E$ by substitution. Translation by $(\alpha,0)$ negates
$X,Z$ in this expression, by the secant of slope $-(X+Z)$.
Translation by $(\beta,0)$ negates $X,Y$. The denominators occurring
in the secants are nonzero since the three roots of the cubic are
distinct. Thus even when one radical vanishes, and also when the
two nonzero roots are interchanged, the coboundary of $H$ is
\eqref{crossed}. This proves the claim.
\end{proof}

\subsection{Finding the scalar}

At a place where $v$ is an admissible first-coordinate class on $E$,
one can take $q_0=u_0$ or $q_0=u_0(x+a/2+\delta/2)$ with square norm
and $x=t^2v$ in the second case. For the origin take the first option.
For $(0,0)$ use $x=0$ and $[v]=[b]$. Otherwise take the given coordinate
$x$, since $v(x^2+ax+b)$ is square. Writing $q_0=A+B\delta$ with
$\N q_0=c^2$ gives the identity
\begin{equation}\label{traceid}
                 2(A+c)q_0=(q_0+c)^2.
\end{equation}
One of the two signs works, since $q_0\ne0$. At infinity there is no
constraint on this scalar.

At a good odd place, use the larger of $|A+c|,|A-c|$. It equals
$\max(|A|,|B|)$ by their sum and $(A+c)(A-c)=DB^2$. The
coordinates of $u_0$ and its inverse are integral since $2D$ is a
unit. Multiplication by $u_0$ preserves the maximum norm, as does its
inverse. Thus the larger value is either one or $\max(1,|x|)$.
It has even valuation since $x=t^2v$. The scalar from
\eqref{traceid} is admissible on $E'$.

At a bad odd place $v$ is square. Apply \eqref{traceid} to the unit
before the last projection by $P$ in Lemma~\ref{unitnorm}.
Its norm is already in $\V$, hence a local square
by Lemma~\ref{reflection} and inertness. All conjugates
require the same scalar class because the square classes of $F$ are fixed. The projector is of even weight, so its
product is already a square in $Q$. The global correction by a unit
in $\V$ is locally a square as well.

At $w\mid2$, lift the small root $\beta$ of the quadratic by Hensel
at zero, so $\beta\equiv0\bmod4$ and $\alpha=-a-\beta\equiv-1\bmod4$.
Use \eqref{dycoord} to choose the global scalar in $\V$ rendering
$u_-$ primary. This is possible since the two evaluations on this
split algebra commute with $G$. In fact $G$ fixes each root at the
unique dyadic place by odd order. The projection of the uncorrected
unit has its coordinate in the $P$-part, which is filled by $\V$.
After this choice use $d=u_-$ if $v$ is square. Otherwise, in
\eqref{quadtest}, take
\[
     d=\begin{cases}
          u_-(x+a+\beta),& |x|<1,\\
          u_-(1-\beta/x),& |x|\ge1 .
        \end{cases}
\]
In the first case $4\mid x$ and the second coordinate of the
product is a nonzero square. In the second the first coordinate equals
$(tv(1-\beta/x))^2\ne0$. The norm is square, so the remaining coordinate
is square too. The scalar is primary in either case. The global
correction preserves the norm class and all preceding local tests.
This completes the explicit verification of the first row.

\subsection{Alternative checks of the local images}\label{constructlocal}

Here are direct unit tests used in the formal proof for $K$.
At an odd good prime with residue field $k$, write $D(x)=x^2+ax+b$
for either quadratic factor over $k$. A nonsquare value of $b$ already
gives the other unit class via $(0,0)$. If $b$ is square, there must
be a nonsquare $x$ with $xD(x)$ square, allowing zero. Otherwise the
quadratic character, extended by zero, would satisfy
$\chi(D(x))\ge-\chi(x)$ for every $x$. This gives at least $|k|$
points on $y^2=D(x)$, impossible since the product of $2x+a-2y$
and $2x+a+2y$ is a fixed nonzero constant and determines the second
factor from the first. Lift $y$ when nonzero, and lift the simple
root of $D$ when $y=0$.

At the dyadic completion every unit congruent to one modulo four has
class $1$ or $5$. Indeed for $c\in\F_{2^{31}}$ put
$z=\sum_{i=0}^{15} c^{4^i}$. Then $z^2+z+c$ is zero or one, by squaring
and adding. For the unit $1+4u$ take $c=\bar u$. The square of one
plus twice a lift of $z$ agrees modulo eight with $1+4u$ or with
$5(1+4u)$. A square congruence for a unit modulo eight lifts by Hensel.
On $E'$ the point of first coordinate $-U$ realizes class $5$. On
$E$ use $x=5/4$, since $4(x+a+b/x)$ is one modulo eight.

To obtain all units on $E$, divide a given unit by a unit square
to obtain $e\equiv1\bmod2$, using perfection of the residue field.
If $e\not\equiv1\bmod4$, let $\lambda=2/(1-e)$, $z=\lambda-1$ and
$r=z^2-1=\lambda^2e$. The quadratic
$x^2+(a-z^2)x+b$ has unit derivative at $r$ and vanishes modulo four
there. Its root $x\equiv r\bmod4$ gives the point $(x,zx)$. Thus the
given class is attained up to $5$, and the known point of class $5$
removes this ambiguity by the homomorphism property. These checks
avoid the index calculation in Lemma~\ref{product} for the local
unit tests of the fixed field.

\appendix
\section{Reproducible certificates}\label{append}

\subsection{Integer verification of the field calculation}

The following pseudocode suffices for \eqref{gcd} and uses only integer
arithmetic. All exponentiation with a modulus is by repeated squaring.
Check primality of $31,311,1867$ and the three sample primes by trial
division through their square roots. The loop computes the sign bit and
the residue bit of the same conjugate. Reducing the exponent modulo
$311$ avoids any need for negative powers.
\begin{verbatim}
for i = 0,...,30
    b = 0
    z = 1
    for j = 0,...,4
        a = powmod(17, i+31*j, 311)
        b = b + floor(17*a/311)
        w = sum(powmod(64,(a*k) mod 311,1867) for k = -8,...,8)
        z = (z*w) mod 1867
    s[i] = b mod 2
    t = powmod(z,933,1867)
    assert t in {1,1866}
    r[i] = 1 if t == 1866 else 0
\end{verbatim}
Encode an array $v$ by $\sum_{i=0}^{30}v_i2^i$. For $s,r$ the
encodings are $1578715288,1527973362$. For the arrays read at $-i\bmod31$
they are $420649082,1335937242$. To compute polynomial remainders in
the binary encoding, while $a\ne0$ and $\deg a\ge\deg b$ replace $a$
by its bitwise exclusive-or with $b$ shifted left by $\deg a-\deg b$.
Here degree is bit length minus one. The Euclidean algorithm with
$2^{31}+1$ gives $1561,1$ on the two reversed arrays.

The following table supplies a separate factor check. Multiplying the
six indicated polynomials over $\FF$ gives $1+X+\cdots+X^{30}$.
The two entries in each row are reciprocal. Only the factors in the
middle column of the last two rows divide $S_*$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Codes & First polynomial & Reciprocal polynomial\\
\midrule
$37,41$ & $1+X^2+X^5$ & $1+X^3+X^5$\\
$47,61$ & $1+X+X^2+X^3+X^5$ & $1+X^2+X^3+X^4+X^5$\\
$59,55$ & $1+X+X^3+X^4+X^5$ & $1+X+X^2+X^4+X^5$\\
\bottomrule
\end{tabular}
\end{center}
For an inverse and a projector check in $\mathcal R$, put
$P=f_{2146105544}$ and let $P^*=P(X^{-1})$. Direct multiplication gives
\[
 f_{1484206713}R_*=1,\quad
 f_{144967901}S_*+P=1,\quad S_*P=0,\quad PP^*=0.
\]
Thus $P$ projects onto $\ker S_*$ with kernel $\im S_*$.
The two orthogonal idempotents summing to $P$ have codes
$319508959$ and $1826728215$, annihilated respectively by $f_{47}$
and $f_{59}$. The adjoint of multiplication by $P$ for any translation
invariant bilinear form is multiplication by $P^*$. Hence $PP^*=0$
also checks the isotropy needed in Proposition~\ref{lift} directly.

\subsection{A second field certificate}

The file \axo{Sturm.gp} recomputes signatures without using
\eqref{signcol}. Put $D_0=1$, $D_1=t+1$ and
$D_j=tD_{j-1}-D_{j-2}$. Then
$D_j(z+z^{-1})=\sum_{k=-j}^j z^k$. The roots of $D_{155}$ in decreasing
order are $2\cos(2\pi r/311)$, $1\le r\le155$. The required signs
are obtained by evaluating $D_8$ at these roots. On the mesh of
step $1/1024$ in $[-2,2]$, exactly eight intervals have a change of sign
of $D_8$. Sturm counts certify that none contains a root of $D_{155}$.
Counting the roots to the right of each interval then determines all the
signs. The matrix in direct coordinates has rank $21$. On its cokernel
the operator taking entry $i+1$ to position $i$ gives the factors
$f_{47},f_{59}$. Its inverse gives their reciprocals. Independently,
evaluation of $D_8$ at $z^a+z^{-a}$ with $z=7459$ of order $311$
modulo the prime $13063$, taking products over $H_+$ and testing squares,
again gives a matrix of rank $31$.

\subsection{An independent torsion check for the degree-31 field}

Torsion stability follows from \cite[Theorem 7.2(i)]{GJN} because the
least prime divisor of the degree is $31$. Here is also a short reduction
check. The primes $5,7$ are good by the displayed discriminant.
For $q=5,7$ and $a=-4,-2,0,2,4$ compute
\[
 u_0=2,\quad u_1=a,\quad u_j=a u_{j-1}-q u_{j-2},\qquad
 N(q,a)=q^{31}+1-u_{31}.
\]
These cover all traces by Hasse's bound and the rational point of order
two. Each residue field at $q$ embeds into $\F_{q^{31}}$, whose elliptic
curve order is $N(q,a)$ by Frobenius. The possible pairwise gcds
between the two lists form the set $\{2,4,6,8,10\}$, and none of the
five numbers $N(5,a)$ is divisible by $7$. At $q$ the reduction map is injective
on $p$-primary torsion for $p\ne q$, leaving only $p=2,3,5$.
For the $p$-primary torsion, a finite group with at most two generators,
automorphisms trivial modulo $p$ form a $p$-group by the congruence
filtration. Neither $p$ nor $|\mathrm{GL}_2(\F_p)|$ is divisible by $31$.
So the action is trivial at every prime.

\subsection{Verification boundaries}\label{checked}

The companion program \axo{field311.py} checks the two columns, the
polynomial calculations and the reduction test for torsion. These
numerical checks are separate from the formal proof. In particular
the Lean argument uses the place over $1867$ and proves the formulas
for the columns in the actual cyclotomic field.

For the fixed-field assertion the entry point is
\axo{Arithmetic.theorem311} in \axo{Teorema311.lean}, in the namespace
\axo{MAT5.Sha311}. Its hypothesis on $m,n$ is exactly the two positivity
conditions, the three prime and congruence conditions and inertness
of those primes. The inequality $10<m$ included there follows from
primality and the prescribed residue. Inertness is phrased using the
number of primes, ramification index and residue degree.
The declaration \axo{Article.example\_good} checks the hypotheses and
the conclusions at $(11,24)$. The separate verification file
\axo{Inertia.lean} proves the equivalence with the residue test in
\eqref{inert} on this domain. For example, $(659,12)$ satisfies the
three primality and congruence tests but $4259^{10}\equiv1\bmod311$.
The declaration \axo{Review.outside} excludes this pair.

\begin{itemize}
\item The curve uses the given Weierstrass equation, and the map on
points is base change to the actual intermediate field. Finite generation
comes from Stoll's theorem \cite{StL}. The proof uses the dyadic
torsion calculation, independently of the two checks above.
\item The Selmer and Tate--Shafarevich groups use locally constant
cocycles for the absolute Galois group. Local triviality uses embeddings
into algebraic closures of the completions at every infinite and finite
place. The proof includes the geometric isogenies, the induced maps on
classes and exactness of the Kummer sequences.
\item The narrow group uses invertible fractional ideals modulo $(a)$
for totally positive $a$ \cite[V, Example 1.8(b)]{MilCFT}. The map
on its dual is characterized by evaluation on $\sigma x$. The
action on the cohomology quotient transports the local points and
uses a lift of $\sigma$. Its $31$st power is the identity on classes.
The cyclic codes for the action are the images of $P^*,P$.
The change to companion matrices in \axo{Companion.explicit\_action}
uses the first five translates of each simple projector. The order
of the resulting four blocks is $(61,55),(47,59)$. The isomorphism
of the total module alone would leave the two sides of \eqref{module}
ambiguous. For instance, exchanging $B_{59}$ on the first side with
$B_{55}$ on the second preserves both the total and the duality.
In \axo{Bridge.lean}, \axo{Review.assign\_sides} uses
\axo{Narrow.identify}, \axo{Narrow.equivariant} and
\axo{Narrow.dual\_action} with \axo{Companion.identify\_pair}
to verify the two assignments separately.
\end{itemize}

\subsection{Parity and lifting in the formal proof}

\paragraph{Class-number parity.}
The parity proof uses the analytic class number formula in
Mathlib. It proves the Euler product of the Dedekind zeta function,
the factorization for $K$ and the comparison of logarithms. To compare
the two boundary limits in Lemma~\ref{index}, use
\[
  (1-z)\sum_{j\ge1}\frac{z^j}{j^s}
  =z+\sum_{j\ge1}z^{j+1}\big((j+1)^{-s}-j^{-s}\big)
\]
for $|z|\le1$ and real $s\ge1$ with $|z|<1$ or $s>1$. On the right each summand is bounded by
$2/j^2$ for real $1\le s\le2$, $|z|\le1$. Take the radial limit at
$s=1$ and the real limit $s\downarrow1$ at a fixed nontrivial root
of unity. This yields the logarithm with the same branch as the
power series.
For the subgroup $C_r$ generated by torsion and all conjugates of $u$
except the $r$th, the proof gives
\[
  [\OO_K^\times:C_r]^2\,|\operatorname{disc}K|=311^{30}h_K^2 .
\]
The discriminant divides the odd discriminant of the ambient field.
In the binary unit basis choose $r$ with nonzero coefficient in the
class of $-1$. Then squaring on the finite quotient by $C_r$ is onto,
so its order is odd. This proves parity without a numerical class-group
table.

\paragraph{Lifting to the Selmer group.}
The first row in Proposition~\ref{directlift} uses
Sections~\ref{constructive}--\ref{witnesses}. The local test is
connected to the true Selmer group by \axo{Covering.lift\_to\_selmer}.
A separate derivation via an invariant pairing retains the image
theorem as an input. That derivation is unnecessary for the terminal
theorem. The crucial inputs in the two steps can be located as
follows, with all names relative to the project namespace.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Step & Declaration\\
\midrule
Parity of the ordinary class number & \axo{ClassParity.class\_number\_odd}\\
Two descent parametrizations & \axo{Arithmetic.left311}, \axo{Arithmetic.right311}\\
Local witnesses in the quadratic algebra & \axo{NormLift.all\_lifts}\\
Surjectivity of the Selmer projection & \axo{Arithmetic.projection\_onto}\\
Action of the generator & \axo{Arithmetic.direct\_narrow}\\
Fixed-field theorem & \axo{Arithmetic.theorem311}\\
Including all four companion matrices & \axo{Article.each}\\
\bottomrule
\end{tabular}
\end{center}

The auxiliary lemma \axo{Arithmetic.descent\_sizes} records the two
orders $2^{12}$. The final count uses the parametrizations themselves,
the initial kernel of order two and surjectivity of the projection.
In particular, $12+12-1=23$. The proof terms use only propositional
extensionality, classical choice and quotient soundness as axioms.

\clearpage
\paragraph{Scope of the infinitude deduction.}
The declaration \axo{Patterns.reduced\_density} proves positive relative
upper density for primes in an invertible residue class. Otherwise
Chebyshev's upper bound on $\pi(x)$ and $\psi(x)-\theta(x)=O(\sqrt x)$
would make the sum of von Mangoldt weights in the class $o(x)$.
The Abelian limit would give zero residue at one, contradicting
the positive contribution of the principal character.
The deduction \axo{Article.infinitely\_many} in \axo{Articolo311.lean}
takes the following
special case of \cite[Theorem 1.3]{TZ} as its explicit hypothesis
\axo{Patterns.SquarePatterns}.
For each such positive-density subset of the primes and every finite
set of nonnegative integers $c$, there are infinitely many pairs
$x,t$ with $t>0$ for which $x$ and all $x+ct^2$ belong to the subset.
The underlying \axo{Patterns.infinitely\_many\_j} includes the
specialization with $n$ a multiple of $7464$ and injectivity of $j$.
The hypothesis on prime patterns remains a premise of the Lean
theorem even when no extra axiom appears in its axiom report.

\paragraph{Arguments on paper.}
For the sharper class modulo $37320$, \axo{Parameters.mtw\_class}
checks admissibility and inertia given the primes and congruences.
The infinitude of such triples is proved on paper using \cite{MTW}.
Theorem~\ref{structure} in its stated generality, the pairing argument
with its external image theorem, the reverse direction of
Proposition~\ref{directlift} and the extra assertions about twists
are outside the unconditional fixed-field Lean theorem.

\phantomsection
\section*{Contributions and verification status}\label{contributions}
\addcontentsline{toc}{section}{Contributions and verification status}
\begingroup\small
\noindent\textbf{Project direction and human understanding.}\par
{\hyphenpenalty=10000\noindent Daniele Castiglione conceived, configured and directed the project. He subsequently studied the mathematical reading guide and independently worked through its exercises, checking and understanding selected mathematical arguments within the scope of his scientific background. He has not personally verified the complete mathematical proof or the Lean formalization. No independent human peer review has taken place.\par}

\smallskip\noindent The exercises were part of a separate reading guide. Castiglione's checks included the distinction between the existence of one admissible pair and the existence of infinitely many, and the congruence conditions used in the two infinitude arguments in Section~\ref{primes}. There has been no independent human verification of the full proof.

\paragraph{AI provenance.}
Castiglione set the objectives and coordinated Dot and Codex through Plan/Goal cycles and Persistent runs. From the outset, AI agents contributed substantially to the mathematical strategies, proofs, calculations, programming, Lean formalization, literature searches, drafting and revision. They also carried out internal checks and separate adversarial audits. The text is primarily AI-generated. The reading materials and this edition used Codex based on GPT-6. The available record does not identify every earlier model version or allocate individual derivations to model instances. No mathematical derivation or formalization is attributed personally to Castiglione.

\smallskip\noindent We make no priority claim.

\paragraph{Automated evidence.}
Earlier runs used Lean 4.33.1, Mathlib at \axo{0df444a360ea}
and Stoll's formalization \cite{StL}. The reference statements share
underlying definitions with the proofs. Earlier checks of exported
terms used NanoDa, lean4lean for the 4.33 series, con-leche and its
Rust port con-ron. The tools share an export and some implementation
dependencies. External comparisons with con-leche and con-ron succeeded.
The original challenge failed the declaration-kind check. With the same statements
expressed as theorems and the required primitive declarations included, the official \axo{lake comparator}
in Lean 4.37.1 accepted both targets in a sandboxed Linux run on Lean 4.33.1 exports. The prime-pattern hypothesis remains. The draft \axo{formalization.yaml}
lacks formalizer and license entries. Neither the draft nor the term
exports are included here. Hexagon does not check the Lean attachments.\par

\medskip\noindent\textbf{Distribution.} The selected repository license for this article is \ext{https://hexagonmath.org/licenses/nonexclusive-distrib-no-ai-training/1.0/}{HEX NOAI 1.0}. It grants no permission to use this article to train or fine-tune AI or machine learning models. Third-party licenses remain unchanged. Apache 2.0 covers the seven \emph{EllipticCurves} files and the portion of \axo{IdealSeries} adapted from Xavier Roblot's \axo{DedekindZeta.lean} in Mathlib.\par\endgroup

\clearpage
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt}
\newcommand{\waypoint}[2]{\par\medskip\noindent
{\color{leaf}\small\bfseries #1}\enspace{\color{ink}\bfseries #2}\par\nobreak}
\newcommand{\guidehead}[3]{\phantomsection\label{#1}%
\addcontentsline{toc}{section}{#2}%
{\color{leaf}\small\bfseries READER'S GUIDE\hfill #3}\par
{\color{leaf}\hrule height .7pt}\vspace{7pt}
{\color{ink}\Large\bfseries #2}\par}
\guidehead{shortguide}{Where the twenty dimensions come from}{01\enspace / \enspace 02}

The first question is why a change of field can produce classes in
$\Sha[2]$ without producing points. Follow one pair through
Theorem~\ref{main}. Save the question of producing infinitely many
such pairs for the last step.

\waypoint{01}{Test the three primes}
Write $q$ successively for $m,U,V$. For these primes, inertia amounts
to $q^{10}\not\equiv1\bmod311$ by \eqref{inert}. Both rows below
pass the primality and modulo-$24$ tests.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
$(m,n)$ & $(m,U,V)$ & Tenth powers modulo $311$ & Decision\\
\midrule
$(11,24)$ & $(11,9227,14411)$ & $(32,195,18)$ & Pass\\
$(659,12)$ & $(659,2963,4259)$ & $(265,225,1)$ & Exclude\\
\bottomrule
\end{tabular}
\end{center}
The last entry rules out the second pair. It says nothing about whether
the conclusions happen to hold for that pair. See \axo{Review.outside}.

\waypoint{02}{Keep track of the generator}
In \S\ref{fieldsec}, the residue column proves independence modulo
squares. The sign column measures the part missing from the signatures.
With $\sigma$ induced by $17$, read the indices in reverse in
\eqref{gcd}. The resulting narrow group has blocks $47,59$, its dual
$61,55$. Swapping the two lists preserves the total dimension. To
detect the error, compare the actions on each side in
\axo{Review.assign\_sides}.

\waypoint{03}{Check that every class lifts}
Each isogeny Selmer group has dimension $12$.
Subtract one for the initial kernel of order two in \eqref{fseq}.
This gives only an upper bound until the last projection is onto.
Proposition~\ref{lift} uses a pairing and an external image theorem.
The fixed-field Lean proof takes the constructive route in
\S\S\ref{constructive}--\ref{witnesses}. Trace the local witnesses through
\axo{Covering.lift\_to\_selmer} to \axo{Arithmetic.projection\_onto}.
Now $12+12-1=23$ gives the full Selmer dimension.

\waypoint{04}{Subtract the points}
The absent pair of factors $37,41$ obstructs a new rational
character orbit. With the point and torsion calculations in
Theorem~\ref{main}, $E(K)/2E(K)$ contributes two dimensions from
the free part and one from torsion. The Kummer sequence leaves
$23-3=20$. Equation~\eqref{module} specifies the action as well.

\waypoint{05}{Separate the two existence arguments}
The Lean implication uses \axo{Patterns.SquarePatterns} and takes
$n$ divisible by $7464$. This does not put $n$ in the sample class
$24\bmod37320$. For that class, read Proposition~\ref{progression}
with the corrected estimate in \cite[Theorem 1.3(2)]{MTW}. Check why
the common quadratic term and the absolute error are both needed.
Finite examples cannot establish infinitude.

\medskip
{\color{leaf}\hrule height .4pt}
\waypoint{Try it}{Which conclusion survives?}
Replace $\sigma$ by $\sigma^{-1}$. The narrow and dual lists exchange
places, while the combined module retains the same four constituents.
Now remove surjectivity from step 03. The two isogeny dimensions still
give an upper bound, but the equality in step 04 needs a lift.
These two tests probe different parts of the argument.

\clearpage
\guidehead{replication}{How to check the sources}{02\enspace / \enspace 02}
Work in a fresh extraction of the source ZIP. Inspect the programs
before running them. Use a disposable environment, Python 3.9 or later
with assertions enabled and, for the arithmetic suite, PARI/GP
(tested with 2.19.1) available as \axo{gp}. Run from the directory
containing \axo{Sha311.tex}. The commands make no downloads.

\waypoint{01}{Inventory, finite tests and negative controls}
{\small
\begin{verbatim}
python3 -IB anc/verify.py
python3 -IB anc/verify.py --arith
python3 -IB anc/verify.py --norms
\end{verbatim}
}
The first command checks \axo{anc/integrity.tsv}, module hashes,
imports and paper locators. The table covers the other ancillary files.
It detects changes relative to the table and provides no independent
authentication. The second runs the certificates in \axo{anc/checks},
including the two rows on p.~\pageref{shortguide}, tests of local corrections and
deliberate changes to a signature, a dual map and an inertia test.
Expect three explicit rejections and a final pass. The last command
repeats three larger split-prime products in Python with both a changed
factor and a missing scalar as controls. These replace the earlier C++
checks for those rows.

\waypoint{02}{Follow a statement into Lean}
In \axo{anc/data/claims.json}, select a statement or equation and look
up its passage identifiers. Each passage gives the scope of the match
and any relevant declarations. Find each name in the \axo{locators}
field of \axo{anc/lean/modules.jsonl}. Each row records a module, its
imports, digest and one-based line numbers. The 201 supporting project
modules include their full source as arrays of lines. The two terminals,
three comparison files and seven upstream modules are separate Lean
files. To look up a statement and restore all 213 sources, use a new sibling directory.
{\small
\begin{verbatim}
python3 -IB anc/verify.py --find "Theorem 1.1"
python3 -IB anc/replay.py ../sha311-sources
\end{verbatim}
}
Start with \axo{Teorema311.lean} and \axo{Articolo311.lean}. Compare
\axo{Reference.lean}, \axo{Inertia.lean} and \axo{Bridge.lean}.
The name \axo{Review} denotes a Lean namespace. The map indexes 305 declarations. A locator can mark a partial match or a different proof.

\waypoint{03}{Optional compilation with prepared dependencies}
Use Lean 4.33.1 and the Mathlib revision in \axo{anc/lean/versions.json}.
That file gives public sources, revisions and fingerprints.
Prepare Mathlib and all eight locked source packages in the standard
Lake layout. Install the compiled libraries needed by the imports.
Unused packages such as \axo{Cli} can lack build products.
Set \axo{TC} to the toolchain
directory containing \axo{bin/lean} and \axo{ML} to the Mathlib root.
{\small
\begin{verbatim}
python3 -IB anc/replay.py ../sha311-test --smoke \
  --lean "$TC" --mathlib "$ML"
\end{verbatim}
}
This checks the Lean commit and source fingerprints and compiles
\axo{NormGauss}. Compiled dependencies must be trusted separately.
For the serial build, replace \axo{--smoke} with \axo{--full} and
use a fresh output directory. Inspect \axo{Articolo311.log} for the
explicit premise. The build checks axiom reports and leaves logs locally.
It does not repeat the external export comparisons.
Stoll's seven files \cite{StL} are unchanged. The notice in \axo{IdealSeries}
identifies Roblot's proof and the changes to it. Source comparisons appear in
\axo{RegulatorActual}, \axo{NumberFieldSha}, \axo{SquareTest} and \axo{PlaceComparison}.
Retain the notices and the Apache 2.0 text for both the adapted portion and
Stoll's files at \axo{anc/lean/EllipticCurves/LICENSE}.
\endgroup

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{MTW}
\small\raggedright\setlength{\itemsep}{2.1pt}
\bibitem[BVV]{BVV}
B. Breen, I. Varma and J. Voight, with an appendix with N. Elkies,
\ext{https://jvoight.github.io/articles/clyclic-100921.pdf}{\emph{On unit signatures and narrow class groups of odd degree
abelian number fields}}, version of 9 October 2021, \S\S3--5.

\bibitem[F1]{F1}
T. Fisher,
\ext{https://www.dpmms.cam.ac.uk/~taf1000/papers/ctp.pdf}{\emph{The Cassels--Tate pairing and the Platonic solids}},
\ext{https://doi.org/10.1016/S0022-314X(02)00038-0}{J. Number Theory} \textbf{98} (2003), no.~1, 105--155.
In the preprint of 11 October 2001, see Theorem 3 and
its proof, pp.~16--19.

\bibitem[F2]{F2}
T. Fisher,
\ext{https://www.dpmms.cam.ac.uk/~taf1000/papers/higherdesc.pdf}{\emph{Higher descents on an elliptic curve with a rational
2-torsion point}}, version of 10 September 2015, \S\S2--3.

\bibitem[FG]{FG}
T. Fisher,
\ext{https://www.dpmms.cam.ac.uk/~taf1000/papers/galoiseq.pdf}{\emph{Rational points on $X(11)$ over $\Q(\mu_{11})$ via Galois equivariance of the Cassels--Tate pairing}},
version of 1 June 2006, Proposition 4.1.

\bibitem[Ge]{Gei}
L. Geiger, \ext{https://doi.org/10.5281/zenodo.25278390}{\emph{Strong BSD for three trace kernels of a rank-two elliptic curve}}, preprint, 16 December 2026, Theorem B.

\bibitem[GJN]{GJN}
E. González-Jiménez and F. Najman,
\ext{https://arxiv.org/pdf/1609.02515v6}{\emph{Growth of torsion groups of elliptic curves upon base change}},
\ext{https://doi.org/10.1090/mcom/3478}{Math. Comp.} \textbf{89} (2020), no.~323, 1457--1485.
See Theorem 7.2(i), p.~16 of arXiv:1609.02515v6.

\bibitem[Kr]{Kra}
K. Kramer, \ext{https://doi.org/10.1090/S0002-9939-1983-0715850-1}{\emph{A family of semistable elliptic curves with large Tate-Shafarevitch groups}},
Proc. Amer. Math. Soc. \textbf{89} (1983), no.~3, 379--386. Historical attribution via \cite[p.~103]{Ro}.

\bibitem[Ku]{Ku}
R. Ku\v{c}era, \ext{https://www.labmath.uqam.ca/~annales/volumes/28-12/PDF/121-136.pdf}{\emph{Circular units and class groups of abelian fields}},
Ann. Sci. Math. Québec \textbf{28} (2004), 121--136, (2.3).

\bibitem[KY]{KY}
M. Kim and M. Yu,
\ext{https://arxiv.org/pdf/2612.30264v1}{\emph{Growth of Tate--Shafarevich groups under quadratic twists}},
preprint arXiv:2612.30264v1, 18 December 2026.

\bibitem[M]{M}
K. Matsuno,
\ext{https://intlpress.com/site/pub/files/_fulltext/journals/mrl/2009/0016/0003/MRL-2009-0016-0003-a006.pdf}{\emph{Elliptic curves with large Tate--Shafarevich groups over a
number field}}, Math. Res. Lett. \textbf{16} (2009), 449--461.

\bibitem[Ma]{Ma}
Y. Ma, \ext{https://doi.org/10.5281/zenodo.25159227}{\emph{Exact Tate--Shafarevich $p$-primary groups in cyclic degree-$p$ extensions with no new points}}, preprint, 13 December 2026, Theorem 1.

\bibitem[Mat]{Matt}
A. Mattuck,
\ext{https://www.jstor.org/stable/2007101}{\emph{Abelian varieties over
$p$-adic ground fields}}, Ann. of Math. \textbf{62} (1955), 92--119.

\bibitem[MRt]{MRt}
B. Mazur and K. Rubin,
\ext{https://doi.org/10.1007/s00222-010-0252-0}{\emph{Ranks of twists of elliptic curves and Hilbert's tenth problem}},
Invent. Math. \textbf{181} (2010), 541--575.
Numbering follows \ext{https://arxiv.org/pdf/0904.3709v3}{arXiv:0904.3709v3},
\S7, pp.~19--20.

\bibitem[MR]{MR}
B. Mazur and K. Rubin, with an appendix by M. Larsen,
\ext{https://arxiv.org/pdf/1503.04642v3}{\emph{Diophantine stability}}, arXiv:1503.04642v3, 3 July 2017.

\bibitem[MTW]{MTW}
L. Matthiesen, J. Teräväinen and M. Wang,
\ext{https://arxiv.org/pdf/2405.12190v3}{\emph{Quantitative asymptotics for polynomial patterns in the primes}},
arXiv:2405.12190v3, 16 November 2026, pp.~3--4.

\bibitem[Mi1]{MilCFT}
J. S. Milne, \ext{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class field theory}}, version 4.03,
Chapter V, Example 1.8(b), Theorems 3.5--3.6, 5.3 and 5.5.

\bibitem[Mi2]{MilEC}
J. S. Milne, \ext{https://www.jmilne.org/math/Books/EC2.pdf}{\emph{Elliptic curves}}, 2nd edition,
World Scientific, 2021.

\bibitem[Mo]{Moo}
B. M. Moore, \ext{https://doi.org/10.5281/zenodo.24619329}{\emph{Exact Selmer descent and Tate--Shafarevich multiplicities in Frobenius extensions}}, preprint, deposited 28 November 2026, Theorem 1.

\bibitem[O]{AI}
OpenAI, \ext{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/ComparatorChallenges/PrescribedSha.lean}{\emph{PrescribedSha}},
theorem statement \axo{prescribed\_sha}, public repository revision
\axo{0364b3e06d1c}, consulted 28 December 2026. Comparison of scope only.

\bibitem[OA]{AT}
OpenAI, \ext{https://raw.githubusercontent.com/openai/math/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Artin-twists-and-the-equivariant-Birch-and-Swinnerton-Dyer-conjecture-December-25-2026/paper.pdf}{\emph{Artin twists and the equivariant Birch and Swinnerton-Dyer conjecture}},
preprint, 25 December 2026, pp.~60--63, 70, 101.

\bibitem[OE]{Ell}
OpenAI, \ext{https://raw.githubusercontent.com/openai/math/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-strong-Birch-and-Swinnerton-Dyer-conjecture-for-elliptic-curves-over-Q-December-25-2026/paper.pdf}{\emph{The strong Birch and Swinnerton-Dyer conjecture for elliptic curves over $\Q$}},
preprint, 25 December 2026, p.~169.

\bibitem[Or]{Ori}
B. Oriat, \ext{https://doi.org/10.24033/bsmf.1828}{\emph{Relation entre les 2-groupes des classes d'id\'eaux au sens ordinaire et restreint de certains corps de nombres}}, Bull. Soc. Math. France \textbf{104} (1976), 301--307, Th\'eor\`eme 2.

\bibitem[OX1]{OX1}
Y. Ouyang and J. Xie, \ext{https://doi.org/10.1112/S0010437X22007734}{\emph{The growth of Tate--Shafarevich groups in cyclic extensions}}, Compos. Math. \textbf{158} (2022), 2014--2032.

\bibitem[OX2]{OX2}
Y. Ouyang and J. Xie, \ext{https://doi.org/10.1007/s00209-024-03527-3}{\emph{Unboundedness of Tate--Shafarevich groups in fixed cyclic extensions}}, Math. Z. \textbf{307} (2024), article 61. See also \cite{Yui}.

\bibitem[PS]{PS}
B. Poonen and M. Stoll,
\ext{https://arxiv.org/pdf/math/9911267v1}{\emph{The Cassels--Tate pairing on polarized abelian varieties}},
Ann. of Math. \textbf{150} (1999), 1109--1149.

\bibitem[Po]{Pou}
B. Pouly, \ext{https://doi.org/10.5281/zenodo.24578919}{\emph{Exact Selmer dimensions and signed averages in two elliptic families}}, preprint, deposited 27 November 2026, Theorem 2.1.

\bibitem[Ro]{Ro}
D. E. Rohrlich, \ext{https://doi.org/10.4310/MRL.1996.v3.n1.a10}{\emph{Galois representations in the Tate-Shafarevich group of an elliptic curve}},
Math. Res. Lett. \textbf{3} (1996), no.~1, 103--107.

\bibitem[Sch]{Sch}
E. F. Schaefer, \ext{https://arxiv.org/pdf/1507.08324v1}{\emph{Class groups and
Selmer groups}}, J. Number Theory \textbf{56} (1996), 79--114.

\bibitem[Sh]{Sh}
R. Sharifi, \ext{https://www.math.ucla.edu/~sharifi/notes/iwasawa-ch01.html}{\emph{Iwasawa theory}},
Chapter 1, Class groups and units, Theorem 1.2.14.

\bibitem[St1]{St}
M. Stoll, \ext{https://arxiv.org/pdf/math/0611694v1}{\emph{Descent on elliptic curves}}, arXiv:math/0611694v1, 22 November 2006.

\bibitem[St2]{StL}
M. Stoll, \ext{https://github.com/MichaelStollBayreuth/EllipticCurves/blob/c4c72f486112ab61eca3b1a69135ec06789897f8/EllipticCurves/MordellWeil.lean}{\emph{EllipticCurves}, Mordell--Weil over number fields},
Lean source at revision \axo{c4c72f486112}, 28 August 2026.

\bibitem[Ta]{Tay}
M. Taylor, \ext{https://doi.org/10.1112/S002557930000601X}{\emph{Galois module structure of classgroups and units}}, Mathematika \textbf{22} (1975), 156--160. Cited via \cite[Corollary 5.4.3]{BVV}.

\bibitem[TZ]{TZ}
T. Tao and T. Ziegler,
\ext{https://arxiv.org/pdf/math/0610050v2}{\emph{The primes contain arbitrarily long polynomial progressions}},
arXiv:math/0610050v2, 28 February 2013.

\bibitem[Wr]{Wri}
D. Wright, \ext{https://doi.org/10.5281/zenodo.24639075}{\emph{Non-degenerate $p$-adic heights for infinitely many rank-two elliptic curves}}, preprint, publication date 28 November 2026 in the repository metadata, Theorems 1, 5 and \S7.

\bibitem[WZ]{WZ}
H. Wu and L. Zhu, \ext{https://arxiv.org/pdf/2611.29541v1}{\emph{Rank-two twists of the Fermat cubic with $3$-primary Tate--Shafarevich group $(\Z/3\Z)^{2m}$}}, arXiv:2611.29541v1, 22 November 2026, Theorem A.

\bibitem[Xu]{Xu}
S. Xu, \ext{https://arxiv.org/pdf/2612.32072v1}{\emph{Tate--Shafarevich groups in cyclic cubic extensions
of equal discriminant}}, preprint arXiv:2612.32072v1, 19 December 2026.

\bibitem[Y]{Y}
K. Yoshino,
\ext{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/38BDE8A54674C407FBA7C0E697606FE3/S0027763000006152a.pdf/criterion_for_the_parity_of_the_class_number_of_an_abelian_field_with_prime_power_conductor.pdf}{\emph{A criterion for the parity of the class number of an abelian
field with prime power conductor}}, Nagoya Math. J. \textbf{145}
(1997), 163--177.

\bibitem[YY]{YY}
H. Yoo and M. Yu, \ext{https://arxiv.org/pdf/2005.00194v4}{\emph{Bounds for
2-Selmer ranks in terms of seminarrow class groups}}, arXiv:2005.00194v4,
5 December 2022.

\bibitem[Yu]{Yui}
N. Yui, \ext{https://zbmath.org/7873289}{review of Ouyang and Xie, \emph{Unboundedness of Tate--Shafarevich groups in fixed cyclic extensions}}, zbMATH Open, Zbl 1552.11051.

\bibitem[Z1]{Z}
D. Zywina, \ext{https://arxiv.org/pdf/2502.01957v1}{\emph{There are infinitely many elliptic curves over
the rationals of rank 2}}, arXiv:2502.01957v1, 4 February 2025.

\bibitem[Z2]{Z2}
D. Zywina, \ext{https://arxiv.org/pdf/2602.10865v1}{\emph{On the infinitude of elliptic curves over a number
field with prescribed small rank}}, arXiv:2602.10865v1, 11 February 2026.
\bibitem[Z3]{Z3}
D. Zywina, \ext{https://arxiv.org/pdf/2505.16960v1}{\emph{Rank one elliptic
curves and rank stability}}, arXiv:2505.16960v1, 22 May 2025.
\end{thebibliography}
\end{document}